\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs,array,graphicx}
\usepackage[margin=26mm]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[hidelinks]{hyperref}
\usepackage{placeins}
\graphicspath{{figures/}}
\hypersetup{pdftitle={Triplet transport and singlet\textendash triplet interference on a finite quaternion gauge\textendash rotor network},pdfauthor={Muacca},pdfsubject={Version 1, first release 2026-12-20}}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\dd}{\mathrm{d}}
\newtheorem{proposition}{Proposition}[section]

\title{Triplet transport and singlet--triplet interference on a finite quaternion gauge--rotor network}
\author{Muacca}
\date{Version 1\\First release: 2026-12-20}
\begin{document}
\maketitle
\begin{abstract}
Can a single excitation band describe both where a spin triplet goes and how its phase evolves relative to a singlet?
We study truncated \(SU(2)\) rotors with a local \(Q_8\) gauge constraint on an eight-vertex network.
Weakening two opposite edges of the inner cycle by \(2.5\%\) after a local rotation interchanges the most responsive outer edges in each of three late time windows.
In the middle window the response at the opposite end falls from \(52.04\) to \(1.72\) percentage points.
For the two symmetrized finite matrices we certify convergence of the canonical generator expansion for the band of shortest six-occupation coverings at \(t=1/16\).
Every tested even order from two through ten identified the leading leg in all six comparisons.
With a common preparation from the full Hamiltonian, a second-order map and a static residual, eighth order was the lowest tested order to meet all four accuracy criteria on both configurations used for order selection.
At this order the late-time root-mean-square error is at most \(0.159\) percentage points for any leg and \(0.0255\) for the complex singlet--triplet signal.
A splitting within a quartet of triplets accounts for the interchange, whereas the mean frequency relative to the singlet controls a large part of the phase error.
Weak, fast components of the received signal involve states outside the band.
On three finite graphs, subtracting two families of interband coherence terms constructed from full eigenpairs leaves less than \(0.43\%\) of the complex coefficient norm in a specified negative-frequency interval.
\end{abstract}
\section{Introduction}\label{sec:intro}

A local spin rotation on one leg of a four-legged network produces a large response on the opposite leg. In a particular late time window the difference in triplet detection rates between a rotated and an unrotated input is \(52.04\) percentage points. Weakening two bonds of the inner cycle by just \(2.5\%\) after the rotation reduces this difference to \(1.72\) points. In the preceding and following windows the same two bonds have the opposite effect. What information about the microscopic dynamics must a reduced description retain to account for such a change?

The answer depends on what the receiver measures. A detector that counts triplets is insensitive to a phase common to the entire spin-one sector. A receiver that measures coherence between a local singlet and a local triplet can detect that phase relative to the spin-zero sector. A common error in the triplet energies can therefore leave a spatial pattern intact while steadily displacing the phase of the received signal. We ask whether one effective Hamiltonian, with one prescription for transforming states and observables, can reproduce both measurements over the same interval.

\subsection{Physical setting}

The network is a finite system of quantum rotors with a right quaternion gauge constraint. Xu and Ludwig coupled \(SU(2)\) rotor fields to quaternion links in a model of noncollinear spin systems \cite{xu}. Their construction distinguishes a physical spin acting on the left from a gauge transformation acting on the right. Here we keep the two lowest rotor representations and specify the electric cost and the graph explicitly. Matter occupation can change in pairs. A detector requiring both endpoints of an edge to be occupied can therefore sample states with different total occupation.

A related measurement problem arises in the propagation of triplons on a quantum dot spin ladder. Cova Fari\~na \emph{et al.}\ used local preparation and readout in the singlet--triplet basis to resolve motion under tunable exchange \cite{cova}. In our network both occupancy and the electric representation of a link enter the local detection event. We also use a phase reversal to test a particular matrix element of the effective motion. The sign change of a hopping term under a sublattice phase pulse is familiar from optical-lattice echo proposals \cite{szpak}. In the ideal four-mode model a midpoint pulse isolates an opposite-leg response \(\sin^2(\kappa T)\), where \(\kappa\) couples opposite legs. A pulse on the full system tests the predicted redistribution between the two ends.

The finite trees studied in Ref.~\cite{paper15} offer a simpler example of the need to transform a source and detector along with a Hamiltonian. There an adjacent neutral pair in the global singlet sector supplies an amplitude on each edge. Here the excitation is prepared by removing a pair from a densely occupied system. Several coverings contribute to the same localized spin disturbance, and the graph contains a cycle. The effective space must retain the internal spin structure of the coverings. No identification of the excitation branches in the two models is assumed.

\subsection{Three tests of a single band}

We first compare the effective and full evolutions on a fixed graph. The common input is prepared with the full Hamiltonian. Once the local operation has been applied, the only change between the two configurations is the strength of two specified edges. We compute each generator and its observation map from the microscopic couplings. The eighth-order truncation is selected by its joint accuracy on these two configurations. This design measures attainable accuracy on a pair of known configurations. Accuracy on an unseen graph is a separate question.

We then separate the motion within a quartet of triplets from the mean frequency measured against a singlet. A localized disturbance can be sensitive to a very small splitting of two levels, while the error in the mean frequency can exceed the error in the splittings by two orders of magnitude. Replacing parts of the approximation one at a time identifies which errors still matter once the main transport pattern is reproduced.

Finally, even the exact restriction to an isolated band has a limited set of transition frequencies. We add four states from a neighboring band and test the resulting change in the time traces. To check that the fast oscillations have a counterpart in the original signal, we evaluate frequency components before subtracting any band contribution. Repeating a separate comparison on three graphs distinguishes the position of a spectral line from the amount of signal it carries.

\section{The quaternion gauge--rotor network and its isolated band}\label{sec:model}

\subsection{A cycle with four outer edges}
The inner cycle of the eight-site graph runs through \(1,3,2,5,1\).
We call the four outer edges \(01,37,26,45\) the legs.
We act on site \(0\), monitor all four legs, and resolve a complex amplitude on the opposite leg \(26\) (Fig.~\ref{fig:network}).
The two routes to that leg allow us to change the propagation while keeping the source and all detectors fixed.

Each site carries the five rotor states retained in Ref.~\cite{paper15}.
The \(j=0\) state is empty and the four \(j=1/2\) states \(\lvert a i\rangle\) are occupied.
The index \(a\) carries a global left \(SU(2)\) spin.
The right index \(i\) transforms locally under the defining doublet \(\mathrm f\) of
\[
 Q_8=\{\pm I,\ \pm i\sigma_x,\ \pm i\sigma_y,\ \pm i\sigma_z\}\subset SU(2),
\]
where the \(\sigma\)'s are Pauli matrices.
Each link carries a function on \(Q_8\).
The Gauss constraint selects the invariant part of the right rotor and incident link indices at every site, including the leaves.
There are no external charges. We retain the electric representations around the cycle explicitly.

Write \(n_p\) for the occupied-site projector, \(N=\sum_p n_p\), and \(P_{e,\rho}\) for the projector onto link representation \(\rho\).
With \(\hbar=1\) and unit cost for any nontrivial electric representation, the microscopic Hamiltonian is
\begin{equation}\label{eq:microscopic}
 H(t)=H_0+tV,\qquad
 H_0=-\tfrac34 N+\sum_e(I-P_{e,\mathbf 1}),\qquad
 V=-\sum_e w_e W_e .
\end{equation}
The projected rotor coupling \(W_e\) exchanges an occupied and an empty endpoint or creates or removes a pair.
At identity link its hopping amplitude is \(1/2\), and the pair created from two vacancies is a product of normalized left and right singlets.
Appendix~\ref{app:numerics} gives the link matrix elements.
All terms preserve total left spin. The \emph{uniform} configuration has \(w_e=1\) on every edge.
For \emph{opposite-edge weakening} we set \(w_{13}=w_{25}=39/40\) during propagation and leave the other weights at unity.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
 site/.style={circle,draw=black!75,fill=white,inner sep=.6pt,minimum size=4.8mm,font=\small},
 bond/.style={draw=black!65,line width=.72pt},
 change/.style={draw=teal!80!black,line width=1.9pt},
 recv/.style={draw=orange!88!black,double=white,double distance=.75pt,line width=.7pt},
 note/.style={font=\footnotesize,align=left}]
\node[anchor=west,font=\small\bfseries] at (-.52,2.52) {(a) Four legs and one cycle};
\foreach \i/\x/\y in {0/0/0,1/1.58/0,3/2.97/1.12,2/4.36/0,5/2.97/-1.12,6/5.94/0,7/2.97/1.91,4/2.97/-1.91}
  \coordinate (n\i) at (\x,\y);
\draw[bond] (n0)--(n1)--(n5)--(n4) (n7)--(n3)--(n2);
\draw[change] (n1)--(n3) (n2)--(n5);
\draw[recv] (n2)--(n6);
\foreach \i in {1,2,3,4,5,6,7} \node[site] at (n\i) {\i};
\node[site,fill=black!85,text=white] at (n0) {0};
\node[note,anchor=north] at (.29,-.33) {rotation};
\node[note,anchor=north] at (5.22,-.33) {receiver};
\node[note,text=teal!75!black] at (1.32,1.04) {\(13\)};
\node[note,text=teal!75!black] at (4.62,-1.04) {\(25\)};
\begin{scope}[xshift=7.08cm]
\node[anchor=west,font=\small\bfseries] at (0,2.52) {(b) Shells at zero coupling};
\draw[-{Latex[length=1.6mm]},thin] (.47,-1.98)--(.47,1.84) node[left,font=\footnotesize]{\(D\)};
\foreach \y/\e in {-1.41/{-\tfrac12},0/{0},1.41/{+\tfrac12}}
  \node[anchor=east,font=\small] at (.38,\y) {\(\e\)};
\draw[thick,orange!88!black] (.65,1.41)--(2.06,1.41);
\draw[very thick,teal!75!black] (.65,0)--(2.06,0);
\draw[thick,blue!45!black] (.65,-1.41)--(2.06,-1.41);
\node[note,anchor=west] at (2.15,1.41) {Upper shell, \(376\) states\\\(N=4\) and \(N=8\)};
\node[note,anchor=west] at (2.15,0) {\textbf{Main band}, \(160\) states\\\(N=6\), eight coverings\\\textcolor{teal!75!black}{Routing quartet \(\mathcal T^{(6)}\)}};
\node[note,anchor=west] at (2.15,-1.41) {Lower shell, \(70\) states\\\(N=8\), one covering\\\textcolor{blue!45!black}{Added quartet \(\mathcal T^{(8)}\)}};
\end{scope}
\begin{scope}[yshift=-2.87cm]
\node[note,anchor=west] (prep) at (-.52,0) {Uniform\\preparation};
\node[note] (rotate) at (2.72,0) {Rotate\\at \(0\)};
\node[note] (prop) at (4.93,0) {Evolve\\for \(T/2\)};
\node[note] (pulse) at (7.55,0) {Optional\\phase pulse};
\node[note] (second) at (10.14,0) {Evolve\\for \(T/2\)};
\node[note] (read) at (12.65,0) {Read\\legs or \(z\)};
\foreach \p/\q in {prep/rotate,rotate/prop,prop/pulse,pulse/second,second/read}
  \draw[-{Latex[length=1.6mm]},black!65] (\p.east)--(\q.west);
\end{scope}
\end{tikzpicture}
\caption{The eight-vertex graph and the three shells closest to the band of interest. The rotation at \(0\) precedes any change to the two heavy edges. The double line marks the receiver. Energies in (b) are measured from \(-3/2\) in microscopic units. Counts refer to the reduced space at zero magnetization (Appendix~\ref{app:numerics}). The two quartets originate in distinct shells. The optional pulse is used only in the experiment of Appendix~\ref{app:modes}.}
\label{fig:network}
\end{figure}

\subsection{Coverings and the energy of a missing pair}
The central element \(-I\) acts with a minus sign on \(\mathrm f\) and trivially on all four one-dimensional representations.
Consequently a site is occupied precisely when an odd number of incident links carry \(\mathrm f\).
Thus \(N\) is even and at least \(N/2\) links cost electric energy.
A matching of the occupied sites by single \(\mathrm f\) links, with all other links trivial, attains the minimum.
We call such a matching a shortest covering. Its energy is
\begin{equation}
 E_N^{(0)}=(-3/4+1/2)N=-N/4 .
\end{equation}
Removing one pair from the fully covered graph costs \(1/2\).
We follow the isolated band issuing from the six-occupation level \(E_*=-3/2\) as the coupling is turned on.

The calculation uses the invariant space generated from shortest coverings at zero left magnetization (Appendix~\ref{app:numerics}).
It has dimension \(28\,227\), with \(7\,115\) and \(12\,572\) states of spin zero and one, respectively.
For \(D=H_0-E_*I\), Fig.~\ref{fig:network} shows three consecutive levels in this space.
The unique perfect covering at \(D=-1/2\) admits \(\binom84=70\) left-spin words.
At \(D=0\), eight coverings admit \(\binom63=20\) words each.
The resulting 160 states divide into \(40,72,40,8\) states of spins \(0,1,2,3\).
During uninterrupted evolution the main-band parts of the inputs below occupy only the spin-zero and spin-one sectors, of combined dimension 112.
At \(D=1/2\), 96 shortest four-occupation states coexist with 280 eight-occupation states carrying excess electric energy.

We use \(\mathcal S^{(N)}\) and \(\mathcal T^{(N)}\) for singlets and triplets descended from the indicated shortest coverings.
For the main and lower shells the superscript gives the occupation of the parent shell at \(t=0\). In the mixed upper shell it denotes predominant overlap with the corresponding shortest seeds, as specified in Section~\ref{sec:families}. Pair fluctuations mix occupations at finite \(t\).
In particular, the four \(\mathcal T^{(6)}\) modes responsible for routing in Section~\ref{sec:mechanism} and the four lower \(\mathcal T^{(8)}\) modes in Section~\ref{sec:limits} belong to different bands.

\section{Preparation, two readouts and accuracy criteria}\label{sec:measurements}

\subsection{A common initial state}
We use coupling \(t_*=1/16\) and report transport time \(T=t^2 u\), where \(u\) is microscopic time.
This choice resolves motion that first appears at second order in \(t\).
Starting from the uniform ground singlet, we coherently average pair removal over all eight edges.
We center a Gaussian amplitude filter on the fourth-order estimate of the gap between the lowest singlets of the six- and eight-occupation bands.
The filter has finite width (parameter 2 in Appendix~\ref{app:numerics}).
The joint success probability is \(2.373\%\). All subsequent measurements condition on this preparation.

The normalized state \(\psi\) lies almost entirely in the lowest singlet of the main band.
At site \(0\), let \(\Sigma_0^z\) act by the left Pauli matrix on an occupied site and by zero on a vacancy.
In separate trials we prepare
\begin{equation}\label{eq:source}
 X_j=\exp(-i\theta_j\Sigma_0^z/2)\psi,\qquad
 (\theta_A,\theta_Z,\theta_+,\theta_-)=(0,\pi,\pi/2,-\pi/2).
\end{equation}
The bare occupation probabilities for \(N=6,4,8\) are respectively \(89.26\%,8.21\%,2.28\%\) for all four inputs.
These probabilities describe the components of a dressed state.
For example, the weight outside the uniform main band after rotation is just \(1.24\%\) for \(X_Z\) and \(0.184\%\) for each of \(X_\pm\).
For opposite-edge weakening we change the two edge couplings immediately \emph{after} the rotation.
The main comparison uses uninterrupted evolution \(X_j(u)=e^{-iuH(t_*)}X_j\).
The intervening pulse in Section~\ref{sec:mechanism} serves as a separate test.

\subsection{Which leg responds, and with what phase?}
On a leg \(e=pq\) we require both endpoints to be occupied, the link to carry \(\mathrm f\), and the two left spins to form a triplet.
With \(L_{pq}\) the swap of these spins, define
\begin{equation}\label{eq:leg}
 D_e=n_p n_q P_{e,\mathrm f}\frac{I+L_{pq}}2,\qquad
 p_{j,e}=\langle X_j(u),D_e X_j(u)\rangle,\qquad
 y_e=100(p_{Z,e}-p_{A,e}).
\end{equation}
The response \(y_e\) is in percentage points (pp). Several legs can register in the same trial. We normalize once, on successful preparation. The endpoint and link conditions are part of the detection event, with no further normalization.

For the phase measurement we fix the endpoint order \(2,6\) and impose the same occupation and link conditions.
Let \(O_S\) and \(O_T\) contract the local spins with the singlet and the zero-magnetization triplet, respectively.
Their outputs \(s_{26}\) and \(r_{26,0}\) have identical spectator indices.
Writing \(\Delta_{+,-}\) for the value in the \(+\) trial minus that in the \(-\) trial, we measure
\begin{equation}\label{eq:receiver}
 z=\Delta_{+,-}\sum_{\rm env}s_{26}r_{26,0}^{*}
   =\Delta_{+,-}\langle O_T^\dagger O_S\rangle .
\end{equation}
The two quadratures can be measured in separate trials using \((O+O^\dagger)/2\) and \((O-O^\dagger)/(2i)\), where \(O=O_T^\dagger O_S\).
The contractions are local. For the global spin sectors a triplet on the bra side and a singlet on the ket side give \(e^{i(E_{\rm T}-E_{\rm S})u}\). The reverse ordering has opposite frequency. We assume no conjugacy relation between their coefficients.

\subsection{Interference at equal occupation probabilities}
The two quarter turns give \(X_\pm=\alpha\mp i\beta\), with
\[
 \alpha=(I-n_0+n_0/\sqrt2)\psi,\qquad \beta=\Sigma_0^z\psi/\sqrt2 .
\]
The scalar term \(\alpha\) has spin zero, and the vector operator acting on the singlet gives a spin-one state \(\beta\).
The rotor Hamiltonian of Eq.~\eqref{eq:microscopic} preserves these sectors exactly in both configurations. This symmetry underlies the following identity. The finite-matrix certificate in Appendix~\ref{app:convergence} treats stored numerical entries separately.
Since each occupation projector \(P_N\) commutes with total spin squared,
\(\langle\alpha(u),P_N\beta(u)\rangle=0\) at every time.
Thus \(p_N^{(+)}(u)=p_N^{(-)}(u)\) even as the probabilities evolve.
The operator \(O_T^\dagger O_S\) also preserves occupation, but connects the two spin sectors.
The difference in Eq.~\eqref{eq:receiver} isolates their interference.

\subsection{Common phase reference and error measures}
We resolve \(z e^{-i\phi(T)}\) into parallel and perpendicular components using
\begin{equation}\label{eq:fixedaxis}
 \phi(T)=2.538T+1.2535605874100928 .
\end{equation}
We fixed the demodulation frequency \(2.538\) in advance. Only the offset comes from 513 early samples of the uniform signal on \(36\le T\le72\) (Appendix~\ref{app:numerics}).
We keep this axis fixed across configurations and approximations.
The window means of the two components depend on the axis. A common rotation leaves the complex root-mean-square (RMS) error unchanged. The physical mean frequency in Section~\ref{sec:mechanism} is determined separately from the spectrum.

We sample \(T_k=k/64\) from 0 through 1200.
Primary scores use the 15\,360 odd-indexed samples in \(720<T<1200\).
The three windows \([921,961]\), \([1025,1065]\) and \([1130,1170]\) each contain 1\,280 such samples.
We also check the even indices.
For each leg we require a late-time RMS error of at most 3 pp and an absolute mean error of at most 3 pp in each window.
For \(z\) the limits are 0.10 for the late-time complex RMS error and 0.10 for the absolute mean error of each rotated component in each window.
In each mean we average the signed difference from full evolution before taking its magnitude.
The tolerances reflect the scale of the leg interchange (about 50 pp) and the complex RMS error of a preliminary three-line estimate (about 0.06).
They impose no bound on individual samples.

\section{Canonical generator and eighth-order effective Hamiltonian}\label{sec:generator}

\subsection{Keeping the coordinates fixed}
At zero coupling the 160 shortest six-occupation states in Section~\ref{sec:model} define an isometric embedding \(J\) into the microscopic space. Let \(\Pi(t)\) project onto the band that evolves from these states. The spectrum of the band alone leaves open how to represent a local disturbance in it. We project each column of \(J\) into the band and orthonormalize the resulting columns symmetrically. Writing \(A(t)=H(t)-E_*I=D+tV\), we obtain
\begin{equation}\label{eq:canonical}
 G=J^\dagger\Pi J,\qquad F=\Pi JG^{-1/2},\qquad
 K(t)=\frac{F^\dagger A(t)F}{t^2}.
\end{equation}
Whenever \(G>0\), we have \(F^\dagger F=I\), \(FF^\dagger=\Pi\) and \(J^\dagger F=G^{1/2}>0\). The last condition fixes the unitary freedom within the band. In particular we can compare matrices at different orders in the original covering and spin coordinates.

For real coupling the direct rotation from the band back to the seed space is
\[
 U_{\rm SW}=\big[(2JJ^\dagger-I)(2\Pi-I)\big]^{1/2},
\]
with the principal square root. In each principal plane, projecting a seed vector onto the band multiplies its length by the cosine of the principal angle. The factor \(G^{-1/2}\) divides out precisely this cosine, so \(F=U_{\rm SW}^\dagger J\). Thus \(t^2K\) is the Schrieffer--Wolff effective Hamiltonian in seed coordinates after the energy shift \cite[Definition~3.1]{bravyi}. Dividing by \(t^2\) gives the generator for the transport time \(T=t^2u\).

\subsection{The approximation used for both measurements}
Write \(t^2K(t)=\sum_{n\ge 2}t^n a_n\). Only even powers occur, as proved in Appendix~\ref{app:convergence}. We count orders before the division by \(t^2\). The standard generator is
\begin{equation}\label{eq:standard}
 H^{(8)}=a_2+t^2a_4+t^4a_6+t^6a_8 .
\end{equation}
The recursion in Appendix~\ref{app:convergence} uses the microscopic \(V\) of each configuration throughout. For example, with \(Q=I-JJ^\dagger\) and \(D_Q\) the restriction of \(D\) to \(\operatorname{ran}Q\), the first excursion out of the seed space and its return give \(X_1=-D_Q^{-1}QVJ\) and \(a_2=J^\dagger VX_1\).

We keep the state and detector map fixed across truncation orders. From the second-order expansion in intermediate normalization, \(J^\dagger Y_2=I\), we form an isometry
\begin{equation}
 X_2=-D_Q^{-1}QVX_1,\qquad
 Y_2=J+tX_1+t^2X_2,\qquad F_2=Y_2(Y_2^\dagger Y_2)^{-1/2}.
\end{equation}
For each trial \(X_j\) and detector \(O\) of Section~\ref{sec:measurements}, the prescription is
\begin{align}
 b(T)&=F_2 e^{-iH^{(8)}T} F_2^\dagger X_j,\qquad
 r=(I-F_2F_2^\dagger)X_j,\nonumber\\
 \langle O\rangle_{\rm approx}(T)&=b(T)^\dagger O b(T)+r^\dagger O r .
 \label{eq:frozen}
\end{align}
We retain the weight of the projected input without renormalizing it. The second term freezes the residual contribution at its initial value. This prescription omits interference between the two components even at \(T=0\). Section~\ref{sec:errors} measures the consequences.

\subsection{Convergence and accuracy at finite order}
\begin{proposition}\label{prop:convergence}
For each of the two symmetrized finite matrices specified in Appendix~\ref{app:convergence}, the 160 levels of \(A(t)\) issuing from zero remain isolated in \((-1/4,1/4)\) for real \(|t|\le 3/32\). The canonical generator \(K(t)\) extends to an even analytic function at zero. Its Taylor series converges in operator norm for
\[
 |t|<125/1793 ,
\]
a disk containing \(t_*=1/16\).
\end{proposition}
The proof in Appendix~\ref{app:convergence} treats the real interval and the complex disk separately. Its numerical bounds apply to exact dyadic symmetrizations of the stored matrices. They require no exact spin symmetry of those entries. To assess a particular truncation, we also compute \(K(t_*)\) independently of the series. The operator norm of \(H^{(8)}-K\) is \(0.000505\) in the uniform configuration and \(0.000480\) with opposite-edge weakening. Figure~\ref{fig:generator} compares these errors with those in the frequencies relevant to the two measurements.

\begin{figure}[htbp]
\centering
\includegraphics[width=.85\linewidth]{generator.pdf}
\caption{Truncation errors at \(t_*=1/16\) in the two configurations. (a) Operator norm of the difference between the order-\(n\) generator \(H^{(n)}\) and \(K\). (b) From the lowest singlet to the four lowest triplets in the band, let \(c\) denote the mean transition frequency and \(\eta_j\) the deviations from it, counting multiplicity. The errors in the mean, \(|\delta c|\), and in the centered frequencies, \(\max_j|\delta\eta_j|\), have different scales (Section~\ref{sec:mechanism}). The curves for the two configurations nearly coincide.}
\label{fig:generator}
\end{figure}

\subsection{Why use eighth order?}
We tested even orders from two through ten against full time traces, changing only the generator in Eq.~\eqref{eq:frozen}. Every tested order identified the most responsive leg in all three windows for both configurations. The more demanding test was to meet all four tolerances simultaneously, including the two for the complex signal. Eighth order was the lowest tested order to do so. We calculated all coefficients from the Hamiltonian without fitting the traces. The two configurations used to select the order are also the ones evaluated in Section~\ref{sec:accuracy}. Appendix~\ref{app:order} gives the comparison by order and the results of the prospective transfer test. The twelfth-order points in Fig.~\ref{fig:generator} concern the generator and its spectrum only.

\FloatBarrier
\section{Transport and phase in the same approximation}\label{sec:accuracy}

\subsection{An interchange of the leading legs}
We compare the unpulsed responses with the source, observation times and detectors held fixed. The first two panels of Fig.~\ref{fig:signal} show the mean \(y_e\) on each leg in each window. On the uniform graph the largest response moves from \(01\) to \(26\) and back to \(01\). Weakening the opposite edges reverses this sequence to \(26,01,26\). Both the full evolution and the eighth-order approximation give these two sequences.

The scale of the interchange is as important as the ordering. In the middle window the uniform receiver response of \(52.042\) pp falls to \(1.724\) pp under weakening. The corresponding eighth-order values are \(51.867\) and \(1.699\) pp. In the two outer windows the full receiver response instead rises from \(2.252\) to \(32.983\) pp and from \(1.316\) to \(40.224\) pp. Part of the response is now on the side legs. In particular, the mean on \(37\) in the first window rises above \(20\) pp. A description that simply exchanges the two ends of the graph would miss this redistribution.

\begin{figure}[htbp]
\centering
\includegraphics[width=.96\linewidth]{signal.pdf}
\caption{Two measurements with the same post-rotation Hamiltonian. (a,b) Mean change in local triplet detection probability between the \(Z\) and \(A\) trials, in percentage points. Neighboring bars compare full and eighth-order evolution. The leading leg in each window changes between (a) and (b). (c) Perpendicular component of the complex difference between the \(+\) and \(-\) trials for the weakened graph in the last window. Both curves use the axis in Eq.~\eqref{eq:fixedaxis}.}
\label{fig:signal}
\end{figure}

\subsection{How closely does the receiver follow?}
In the final window after weakening, the mean modulus of the complex signal is \(0.54104\) in full evolution and \(0.54055\) at eighth order. The near agreement of these two numbers hides a visible displacement of the perpendicular component in Fig.~\ref{fig:signal}(c). Its mean is \(-0.19881\) in the full calculation and \(-0.23459\) in the approximation. We retain this displacement when scoring the signal. In particular, we do not calibrate a second phase reference after the change of couplings.

\begin{table}[htbp]
\centering
\caption{Errors of the eighth-order prescription in Eq.~\eqref{eq:frozen} relative to full evolution. The first column of errors gives the largest of four leg RMS errors. Window errors are maxima of absolute signed means over all windows and either four legs or two fixed-axis components. All columns use the primary odd grid. The complex RMS includes late samples even when \(|z|\) is small.}
\label{tab:accuracy}
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Configuration & Leg RMS (pp) & Leg window (pp) & Complex RMS & Axis window\\
\midrule
Uniform  & 0.1310 & 0.1858 & 0.02546 & 0.04283\\
Weakened & 0.1589 & 0.1824 & 0.02396 & 0.03578\\
\midrule
Upper limit & 3 & 3 & 0.10 & 0.10\\
\bottomrule
\end{tabular}
\end{table}

All four errors in Table~\ref{tab:accuracy} lie within the tolerances of Section~\ref{sec:measurements}. The same comparisons pass on the interleaved grid. The last two columns measure errors in the complex plane. They remain well defined through amplitude minima where an error in the argument alone would become unstable.

\subsection{Does the model need the changed couplings?}
One way to quantify the size of the effect is to keep the entire uniform eighth-order prediction and score it against the full weakened evolution. For this comparison we pool the squared errors with equal weights for all four legs and all late times. The pooled RMS is \(23.94\) pp, and the complex RMS is \(0.5024\). Recomputing the generator and map from the weakened Hamiltonian reduces these to \(0.1030\) pp and \(0.0240\). The pooled leg error can be smaller than the maximum in Table~\ref{tab:accuracy} because it also includes the less affected legs.

The calculation thus resolves a change much larger than its own error in either measurement. To understand the origin of this sensitivity we turn to the frequencies of the states excited by the local rotation.

\FloatBarrier
\section{Triplet splittings and the mean frequency relative to the singlet}\label{sec:mechanism}

\subsection{Two combinations of the same four frequencies}
Consider the lowest singlet and the four lowest triplets within the main band. With \(\epsilon=(E-E_*)/t^2\) write
\begin{equation}\label{eq:quartet}
 \omega_j=\epsilon_{{\rm T},j}-\epsilon_{\rm S}=c+\eta_j,\qquad
 c=\tfrac14\sum_{j=1}^4\omega_j,\qquad \sum_{j=1}^4\eta_j=0 .
\end{equation}
Each mode counts once, including members of a degenerate pair. We use \(c_n\) for the mean at order \(n\). An overall phase on a total-spin sector cancels in every matrix element of the scalar detector \(D_e\) within that sector. Thus the motion due to the quartet in a leg measurement involves differences \(\eta_j-\eta_k\). In the cross terms of Eq.~\eqref{eq:receiver}, the same triplets can interfere with the singlet. There the common phase \(cT\) survives.

\subsection{Why the leading leg changes}
Projecting four local disturbances onto this quartet fixes a basis indexed by the legs in the order \(01,37,26,45\) (Appendix~\ref{app:modes}). In this basis the restriction of the eighth-order generator takes the form
\begin{equation}\label{eq:four}
 H_{\rm leg}=dI+aA_{\rm leg}+bB_{\rm leg}+\kappa A_{\rm leg}B_{\rm leg}.
\end{equation}
Here \(A_{\rm leg}=(12)(34)\) and \(B_{\rm leg}=(14)(23)\) permute the four \emph{positions} in the list. Each takes a leg to a neighbor, and their product takes it to the opposite leg. From a unit input on \(01\), let \(p_e^{\rm leg}(T)\) denote the squared amplitude on leg \(e\) in this ideal four-dimensional problem. The two end weights obey
\begin{equation}\label{eq:beats}
 p_{01}^{\rm leg}-p_{26}^{\rm leg}=
 \cos[(a+b)T]\,\cos[(a-b)T]\,\cos(2\kappa T).
\end{equation}

For uniform couplings \(a=b=0.01502618\) and \(\kappa=0.00146268\) to the displayed precision. Weakening the two bonds changes these to \(a=0.01338641\), \(b=0.01602260\) and \(\kappa=0.00143266\). The middle pair of eigenvalues splits by \(2|a-b|=0.00527237\). This small splitting introduces a slow beat. Its first zero at \(T=\pi/(2|a-b|)\simeq595.86\) precedes all three observation windows.

\begin{figure}[htbp]
\centering
\includegraphics[width=.95\linewidth]{quartet.pdf}
\caption{Effect of lifting the degeneracy of the middle pair. (a) The factor \(\cos[(a-b)T]\) stays at one for equal couplings. With opposite-edge weakening it changes sign before the three shaded windows. (b) The product in Eq.~\eqref{eq:beats} on an expanded time scale. Positive values favor the starting leg. The weights refer to the ideal quartet, with unit total probability.}
\label{fig:quartet}
\end{figure}

In both configurations the sum factor has signs \(-,+,-\) in the three windows, and the opposite-leg factor is negative throughout them. Only the difference factor changes sign between configurations (Fig.~\ref{fig:quartet}). Computing all four ideal window means also gives the leading legs in Fig.~\ref{fig:signal}. The actual response in that figure includes dressing, projection onto the physical detectors and contributions from the rest of the band. In particular, the ideal weights cannot be interpreted as local detection rates.

A separate experiment tests the redistribution predicted by the ideal model. A midpoint phase reversal on \(37\) and \(45\) cancels the two neighbor terms of the ideal generator and leaves \(p_{26}^{\rm leg}=\sin^2(\kappa T)\). In full uniform evolution we applied the physical pulse at \(T=575\) and read the legs at \(1150\). Relative to uninterrupted evolution, \(y_{26}\) increased by \(52.990\) pp while \(y_{01}\) decreased by \(51.911\) pp. The physical pulse acts in the full space, including modes outside the quartet. This test alone does not fix the sign of \(\kappa\). Appendix~\ref{app:modes} gives the distinct approximation used for the pulse experiment.

\subsection{Phase error at nearly equal moduli}
For the uniform and weakened graphs respectively, \(c_8=2.53339706\) and \(2.52505805\). Taking approximation minus full result, we find
\[
 \max_j|\delta\eta_j|=(4.93,5.53)\times10^{-7},\qquad
 \delta c=(-6.81,-6.38)\times10^{-5}.
\]
The mean error is over a hundred times the largest centered error. At \(T=1045\) it contributes \(-0.0711\) and \(-0.0667\) radians to the phases of the positive-frequency terms in Eq.~\eqref{eq:quartet}. The argument of their sum with other components need not change by this amount.

To quantify the contribution from relative phase without dividing by a small signal, let \(v\) be the approximate complex value and \(z\) the full value. We use
\begin{equation}\label{eq:phasemse}
 |v-z|^2=(|v|-|z|)^2+2\bigl(|v||z|-\operatorname{Re}(vz^*)\bigr).
\end{equation}
The second term is an amplitude-weighted measure of phase mismatch, continuous even at a zero of either amplitude. It accounts for \(96.48\%\) and \(98.43\%\) of the respective late mean squared errors. This decomposition includes every source of phase error. A selective change to the generator can test the importance of the mean alone.

\subsection{Changing the mean while preserving all splittings}
As a control we start from the sixth-order generator and shift its entire spin-one block of dimension 72 by a constant,
\begin{equation}\label{eq:shift}
 H_{\rm shift}=H^{(6)}+(c_8-c_6)P_1^{\rm spin}.
\end{equation}
This sets the mean to the eighth-order value without changing any triplet eigenvector or spacing. The shift follows from the two truncations alone. The leg responses are invariant under this change, as confirmed to within \(1.1\times10^{-10}\) pp. Yet the complex RMS error falls from \(0.16654\) to \(0.04910\) on the uniform graph and from \(0.16044\) to \(0.03594\) on the weakened graph. Correcting one frequency removes much of the discrepancy. The remaining difference from Table~\ref{tab:accuracy} shows how much precision would be lost by making only this correction.

\FloatBarrier
\section{What limits the eighth-order approximation?}\label{sec:errors}

\subsection{Changing one ingredient at a time}
Equation~\eqref{eq:frozen} makes three approximations. It truncates the generator, uses a finite-order map for both the source and the detector, and makes a static, incoherent contribution from the remaining state. Starting from the same standard calculation, we replace \(H^{(8)}\) by \(K\), replace \(F_2\) by \(F\), or omit the static term. On changing the map we recompute the residual with that map. In every case we measure the error against the original full evolution.

\begin{figure}[htbp]
\centering
\includegraphics[width=.95\linewidth]{errors.pdf}
\caption{Separate changes to Eq.~\eqref{eq:frozen}. Each modified calculation differs from the standard one in a single respect. (a) Maximum leg RMS error in percentage points. (b) RMS distance between the two complex signals. The reference generator \(K\) and map \(F\) come from the full band and serve as diagnostics.}
\label{fig:errors}
\end{figure}

How much of the remaining complex error is sensitive to the mean frequency alone? We compute the mean \(c_{\rm ref}\) from the full band and shift all 72 spin-one levels by the same amount in each configuration,
\begin{equation}\label{eq:shift8}
 H' = H^{(8)}+(c_{\rm ref}-c_8)P_1^{\rm spin}.
\end{equation}
Here \(P_1^{\rm spin}\) projects onto the spin-one sector. This shift preserves every triplet spacing and leaves the leg responses unchanged. The complex RMS error falls to \(0.00677\) on the uniform graph and \(0.00425\) on the weakened graph. This intervention uses full-system energies after the comparison. Table~\ref{tab:accuracy} reports the original predictions. Appendix~\ref{app:checks} gives both grids and the change in mean squared error.

Replacing the entire generator by \(K\) reduces the complex RMS error from \(0.02546\) to \(0.00162\) in the uniform configuration and from \(0.02396\) to \(0.00122\) in the weakened one. The other changes have little effect on this error (Fig.~\ref{fig:errors}). The phase sensitivity found in Section~\ref{sec:mechanism} thus persists in a comparison using the entire band.

The leg measurement gives a different ordering. With the reference generator alone, the maximum leg RMS errors are \(0.131\) and \(0.161\) pp, a slight increase in the second case. Using the reference map alone reduces the two errors to \(0.106\) and \(0.125\) pp. Simply omitting the static term gives \(0.104\) and \(0.086\) pp. Each comparison measures the net effect of a change in a quadratic observable. The three differences need not add to the result of changing all three ingredients together.

\subsection{Effect of increasing the order}
Increasing the generator order to ten at fixed \(F_2\) and with the same static prescription reduces the two complex RMS errors to \(0.00452\) and \(0.00413\). In contrast, the maximum leg RMS error with opposite-edge weakening increases from \(0.1589\) to \(0.1619\) pp. Eighth order meets the tolerances for both readouts. An experiment requiring a more accurate phase could justify a higher order even if the leg errors were already acceptable.

To examine the frequency error itself, we diagonalized the band generators at \(t=n/64\) for \(n=2,\ldots,6\) in both configurations. In the sequence of even orders from two to twelve, the signed error in \(c\) changed sign and decreased in magnitude in all 50 comparisons between successive truncations. This alternation is indexed by expansion order. It carries no time frequency. The numerical pattern is specific to these levels and couplings, and the two largest couplings exceed the radius guaranteed in Proposition~\ref{prop:convergence}. We did not assess twelfth-order time traces.

\subsection{Which part of the residual changes the leg error?}
The static term is small in absolute size, yet removing it improves the leg scores. To locate its contribution, consider the four lowest triplets in the shell \emph{below} the main band. Denote their orthonormal eigenvectors by the columns of \(U\). For a band map \(L\) and trial \(X_j\) split the discarded state as
\begin{equation}
 P_\perp=I-LL^\dagger,\qquad
 q_0=\Pi_{\operatorname{ran}(P_\perp U)}P_\perp X_j,\qquad
 r'=P_\perp X_j-q_0 .
\end{equation}
Here \(\Pi_{\operatorname{ran}}\) denotes the orthogonal projector onto the specified range. Projecting out \(L\) first matters because the approximate \(F_2\) overlaps the lower states. For \(L=F\) one simply has \(q_0=UU^\dagger X_j\).

Adding the initial detector values of \(q_0\) alone to the evolving eighth-order term gives errors of \(0.129\) and \(0.157\) pp. These nearly recover the errors obtained with the entire static term. Across both configurations, four generators and five maps, all 40 combinations give an increase in the maximum leg RMS error on adding \(q_0\) alone and a small decrease on adding \(r'\) alone, on both grids. The static expectation of the complete residual also contains \(q_0^\dagger D_e r'\) and its conjugate.

The direction of the effect has a simple explanation. In the exact lower quartet the contribution of its own intensity to \(y_{01}\) is about \(0.161\) pp initially. Evolving that quartet reduces its late mean to \(0.061\) and \(0.027\) pp, respectively. The static term keeps an excess on the starting leg throughout the observation period.

There is also a spectral reason to propagate these states. All differences of eigenvalues in the exact main band are bounded by its width, \(11.606\) or \(11.528\) in transport units. Yet the residual of the complex signal contains a group near \(\omega=-124.2\), close to the unperturbed shell difference \(-1/(2t_*^2)=-128\). A calculation with only in-band differences cannot generate such a line. We next test whether the same lower quartet can account for both observations.

\FloatBarrier
\section{Extending the retained space by four states}\label{sec:limits}

\subsection{Intensity on a leg and interference at the receiver}
The group near \(-124.2\) is weak. At the selected bins defined in Section~\ref{sec:branches} its amplitudes are \(9.35\times10^{-4}\) and \(6.10\times10^{-4}\), compared with \(0.624\) and \(0.541\) for the largest window means of \(|z|\). These scales motivate a frequency-resolved test in addition to the time-domain comparison.

The group was identified in an exploratory analysis of the residual. We use the four lowest \(\mathcal T^{(8)}\) states from the full Hamiltonian, with diagonal transport energies \(\Lambda\). Their weight in \(X_Z\) is \(0.16086\%\) and \(0.16113\%\). For each trial the reference calculation changes from \(\mathrm{Ref}_{160}\) to \(\mathrm{Ref}_{164}\) by replacing \(b\) with \(b+q\), where
\[
 b=F e^{-iKT}F^\dagger X_j,\qquad q=Ue^{-i\Lambda T}U^\dagger X_j .
\]
Both omit the remaining state. Here \(\Lambda_{aa}=(E_{{\rm T},a}^{(8)}-E_*)/t_*^2\), where the superscript indicates the eight-occupation origin of the lower shell. The cross terms require the same energy origin as \(K\). The quadratic term in \(q\) supplies most of the improvement on the legs. Interference between \(q\) and \(b\) supplies the fast part of the complex signal. In particular, a purely spin-one component cannot by itself distinguish the \(+\) and \(-\) trials.

We also test a hybrid extension of Eq.~\eqref{eq:frozen}. To avoid counting any component twice we use \(G_\perp=\operatorname{polar}[(I-UU^\dagger)F_2]\) in place of \(F_2\), leave \(H^{(8)}\) fixed, and add \(q\) coherently. Both the standard and extended calculations include the static term for their own discarded space. The extra energies and vectors in this test are full-system inputs.

For \(e=z_{\rm model}-z_{\rm full}\), use the \(N_s=76\,800\) samples on \(0\le T<1200\), the periodic Hann window \(h_j=\sin^2(\pi j/N_s)\) and the unnormalized two-sided discrete Fourier transform. The power in a frequency set \(B\) is
\begin{equation}\label{eq:power}
 P_B(e)=\frac{\sum_{\omega_k\in B}|\operatorname{FFT}(he)_k|^2}
                  {N_s\sum_j h_j^2},\qquad \omega_k=2\pi k/1200
\end{equation}
with signed bin indices. We require the four time-domain tolerances and a decrease in complex RMS on both grids. We also require at most \(50\%\) of the original residual power above \(|\omega|=12\) and at most \(10\%\) in the previously identified interval \([-124.40,-124.10]\).

\begin{table}[htbp]
\centering
\caption{Adding the lower quartet. RMS columns report the percentage \emph{decrease} in late errors. Power columns report the percentage \emph{remaining} over the full time interval. Each denominator is the value before extension in the same row. Bold entries in the last column exceed the \(10\%\) limit on the narrow interval.}
\label{tab:extension}
\small
\begin{tabular}{@{}llrrrr@{}}
\toprule
& & \multicolumn{2}{c}{RMS decrease (\%)} & \multicolumn{2}{c}{Power remaining (\%)}\\
\cmidrule(lr){3-4}\cmidrule(l){5-6}
Starting point & Graph & Max. leg & Complex & High range & Near \(-124.2\)\\
\midrule
\(\mathrm{Ref}_{160}\) & Uniform & 87.22 & 33.07 & 43.53 & 0.01094\\
 & Weakened & 86.53 & 20.44 & 34.08 & \(4.12\times10^{-7}\)\\
Eighth order & Uniform & 88.83 & 0.0624 & 49.85 & \textbf{11.61}\\
 & Weakened & 90.09 & 0.0116 & 41.00 & \textbf{10.75}\\
\bottomrule
\end{tabular}
\end{table}

The reference extension passes in both configurations (Table~\ref{tab:extension}). The hybrid improves the leg errors by about \(90\%\), yet it misses the narrow-interval criterion in both cases. Its complex RMS decreases by less than \(0.07\%\). The large leg improvement persists if we include a static term on both sides of the reference comparison (\(89.58\%\) and \(91.74\%\)) or use \(G_\perp\) on both sides of the hybrid comparison (\(86.29\%\) and \(87.52\%\)).

\subsection{Why the hybrid leaves a visible residual}
Within the main band the errors in the singlet and triplet energies partly cancel in their difference. In the hybrid, the lower energy is fixed at its full value. The entire singlet error, \(+0.0003694\) or \(+0.0003505\), enters the difference with a minus sign. By \(T=1045\) it gives a phase error of \(-0.386\) or \(-0.366\) radians. The magnitudes of the four line coefficients with \(G_\perp\) are also only about \(72\%\) of their reference values. In a subsequent diagnostic, replacing only the frequencies by their reference values reduces the narrow-interval percentages to \(7.81\) and \(7.67\). Replacing only the coefficients gives \(5.29\) and \(4.26\). Both effects matter, and the original comparison remains the one in Table~\ref{tab:extension}.

\begin{figure}[htbp]
\centering
\includegraphics[width=.84\linewidth]{fft.pdf}
\caption{Residual spectra before and after the reference extension. Periodic Hann amplitudes \(|\operatorname{FFT}(he)_k|/\sum_j h_j\) in two frequency intervals. The left group is suppressed when the lower quartet is included. Near \(-133.5\) the two spectra nearly coincide. Table~\ref{tab:extension} reports integrated power ratios.}
\label{fig:fft}
\end{figure}

The largest remaining high-frequency peak now lies near \(-133.5\) (Fig.~\ref{fig:fft}). Its amplitude at the same bin was already nearly as large before extension. To identify both groups independently of any band subtraction, we return to the original complex signal. The next two tests compare complex amplitudes at selected bins and coefficient norms in an interval, each relative to the full signal. Table~\ref{tab:extension} instead measures residual power relative to its value before extension.

\FloatBarrier
\section{Interband frequencies and their weights on three graphs}\label{sec:branches}

\subsection{Two ways to obtain a negative frequency}
A frequency in the original signal requires both an energy difference and a nonzero matrix element. For a complete set of spin eigenstates \(|j\rangle\), put \(x_{j,\pm}=\langle j|X_\pm\rangle\) and \(O=O_T^\dagger O_S\). Then
\begin{equation}\label{eq:spectral}
 z(T)=\sum_{i,j} A_{ij} e^{i(E_i-E_j)T/t^2},\qquad
 A_{ij}=(x_{i,+}^*x_{j,+}-x_{i,-}^*x_{j,-})\langle i|O|j\rangle .
\end{equation}
Only cross terms between spin zero and spin one survive. Both orderings enter the full sum. Since \(O\) is not Hermitian, the coefficients in the two directions need not be complex conjugates.

We examine terms with the global triplet on the bra side, so the microscopic angular frequency is \(\nu=E_{\rm T}-E_{\rm S}\). A triplet below a main-band singlet gives a negative frequency. So does a main-band triplet below an upper singlet. The labels \emph{lower} and \emph{upper} refer to the shell outside the main band. In the first group we take the four lowest \(\mathcal T^{(8)}\) states and the lowest \(\mathcal S^{(6)}\) state. In the second we take the four lowest \(\mathcal T^{(6)}\) states and two \(\mathcal S^{(4)}\) states. These pairs were identified by spectral exploration. We test their contribution to the signal before any subtraction.

\subsection{The microscopic gap and the transport clock}
We hold the rotated inputs at their \(t_*\) values and change only the coupling during propagation. We use \(t=n/64\) with \(n=2,\ldots,6\) for the lower group and \(n=2,3,4\) for the upper group. At \(t_*\) the selected upper singlets rank 39 and 40 in increasing energy among 88 singlets in the upper shell. We track their span by projection at successive smaller couplings. The minimum singular value between successive spans exceeds \(0.99748\). The minimum eigenvalue of the projection onto shortest four-occupation seeds within the tracked subspace exceeds \(0.962\).

Let \(g_-\) be the energy of the main singlet minus the mean energy of the selected lower triplets, and \(g_+\) the mean energy of the two upper singlets minus that of the main quartet. We count multiplicities in each mean. The positive frequency scales are
\begin{equation}
 \Omega_\pm=g_\pm/t^2 .
\end{equation}
At every shared coupling \(g_-<1/2<g_+\), and the two gaps approach \(1/2\) from opposite sides as \(t\) decreases. On the uniform graph, \((\Omega_-,\Omega_+)\) changes from \((124.188,133.509)\) at \(1/16\) to \((507.996,517.692)\) at \(1/32\).

\begin{figure}[htbp]
\centering
\includegraphics[width=.98\linewidth]{scaling.pdf}
\caption{Frequency and visibility with the preparation held fixed. (a) Microscopic gaps compared with the energy \(1/2\) of a missing pair. (b) Magnitudes in transport units on logarithmic axes. The two configurations nearly overlap. (c) Relative error of the complex amplitude at the bin chosen separately for each group and coupling, in percent. The comparison uses the entire signal in Eq.~\eqref{eq:spectral}.}
\label{fig:scaling}
\end{figure}

The divergent scale in Fig.~\ref{fig:scaling}(b) has two ingredients. Removing one pair costs \(1/2\) at zero coupling, while a unit of transport time takes \(1/t^2\) units of microscopic time. The lower branch has the local expansion
\[
 \Omega_-=\frac{1}{2t^2}+d_-+O(t^2),\qquad
 d_-=-4.074\ \text{or}\ -3.986 .
\]
The main singlet shifts down more strongly than the lower triplets. The corresponding second-order calculation for the upper states gives \(d_+=5.758\) and \(5.699\) (Appendix~\ref{app:modes}). For the upper group we have numerical agreement with the tracked subspaces at three couplings per configuration.

\subsection{Is the component visible in the original signal?}
The individual lines can split about their mean, and their superposition determines the maximum in a finite time record. At the two weakest couplings the frequencies of interest also exceed the Nyquist angular frequency \(64\pi\) of the saved traces. We therefore use the continuous Hann integral with \(L=1200\),
\begin{equation}\label{eq:hann}
 Z_k=\frac{2}{L}\int_0^L\sin^2(\pi T/L)\,z(T)e^{-2\pi i k T/L}\,\dd T.
\end{equation}
Each exponential \(e^{i\omega T}\) contributes the kernel
\[
 \mathcal H(x)=e^{i\pi x}\frac{\operatorname{sinc}x}{1-x^2},
 \qquad x=\frac{\omega L}{2\pi}-k,\qquad
 \operatorname{sinc}x=\frac{\sin(\pi x)}{\pi x}
\]
with continuous limits at \(0,\pm1\). This evaluates the finite-window transform from eigenpairs without resampling.

For each of the four or eight terms, take the floor and ceiling of its bin coordinate \(\omega L/(2\pi)\). Among those integers choose the one maximizing the modulus of the coherent sum \(Z_k^{\rm sel}\) from the selected terms. We fix this bin before evaluating \(Z_k\) with both directions of all \(7\,115\times12\,572\) spin pairs. The relative complex difference \(|Z_k^{\rm sel}-Z_k|/|Z_k|\) is below \(0.00659\%\) over the ten lower cases and reaches at most \(0.02963\%\) to the displayed precision over the six upper cases. Both satisfy a \(10\%\) amplitude tolerance. This check establishes the presence of those components in the continuous signal. Other bins of the discrete spectrum can still be affected by aliasing.

\subsection{From selected lines to a frequency interval}\label{sec:families}
On the uniform eight-site cycle at \(t_*\), the eight upper terms reduce to three distinct frequencies after degeneracies are combined. In a post hoc comparison with the interval calculation below, these three groups accounted for \(19.91\%\) of the weight in the microscopic interval \(-0.60\le\nu\le-0.40\), or \(45.99\%\) of the upper family defined below. A precise match at a single bin therefore leaves a question about the rest of this interval.

For a graph with \(N_v\) vertices we group the full eigenstates in energy windows of half-width \(0.25\) about \(-N/4\), for \(N=N_v,N_v-2,N_v-4\). We include all pairs in the two families
\begin{align}
 \text{lower}\quad &(\mathcal T^{(N_v)},\mathcal S^{(N_v-2)}),\nonumber\\
 \text{upper}\quad &(\mathcal T^{(N_v-2)},\mathcal S^{(N_v-4)}).
 \label{eq:families}
\end{align}
The upper shell has mixed parentage already at zero coupling. To resolve degeneracies, we sort microscopic singlet energies and group the smallest unused energy with all those within \(10^{-10}\) above it. In each group we compress the projector onto the shortest \(N_v-4\) seeds and require its minimum eigenvalue to exceed \(1/2\). A group with eigenvalues on both sides of the selection rule would leave the classification unresolved. In the three calculations the smallest selected eigenvalue was \(0.8714\) to four decimals and the largest excluded one was below \(5.7\times10^{-6}\). This grouping of energies is separate from the grouping of frequency differences below. For the graphs O6, O8 and C8 described below it retains \(5/15\), \(26/68\) and \(32/88\) upper singlets, respectively.

\subsection{What changes with the graph?}
Start with the five edges \(01,13,32,37,26\) of the open graph O6. Adding \(15,45\) gives O8. Closing the cycle by \(25\) gives C8, the graph of Section~\ref{sec:model}. Here each graph has uniform coupling \(t_*\) and its own preparation. We average pair removal over its edges and recompute the filter center for the gap between \(N_v\) and \(N_v-2\) at the same width. The probabilities of successful preparation are \(0.037961\), \(0.025441\) and \(0.023728\). We condition on success in each case.

We sort microscopic frequencies and form a group from the least unused value and all values within \(10^{-10}\) above it. Its least value sets membership in the negative interval. We sum the complex coefficients within each group before squaring. For C8 we retain terms of magnitude greater than \(10^{-16}\). Appendix~\ref{app:checks} reports the sensitivity to grouping and threshold. Let \(a\) be the vector of grouped coefficients of the complete signal in the interval and \(\ell,h\) those of the two families on the very same groups. Define
\begin{equation}\label{eq:weight}
 W_-=\|a\|_2^2,\quad W_{\rm low}=\|\ell\|_2^2,\quad
 W_{\rm up}=\|h\|_2^2,\qquad R(m)=\frac{\|a-m\|_2^2}{W_-}.
\end{equation}
If \(W\) includes all frequencies, the fractions \(W_-/W\) are \(1.52\times10^{-5}\), \(8.45\times10^{-4}\) and \(1.57\times10^{-5}\). We ask how much of this small part of the signal the two families reproduce, including their signs and phases.

\begin{table}[htbp]
\centering
\caption{Residual coefficient norms in \(-0.60\le\nu\le-0.40\). The three percentages give \(100\sqrt{R(m)}\) for the indicated subtraction. The last column compares squared norms of the two families.}
\label{tab:weights}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Graph & Lower only & Upper only & Both & \(W_{\rm up}/W_{\rm low}\)\\
\midrule
O6 & 92.44\% & 38.14\% & 0.0883\% & 5.875\\
O8 &  7.24\% & 99.74\% & 0.4268\% & 0.00525\\
C8 & 65.80\% & 75.30\% & 0.1953\% & 0.763\\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[htbp]
\centering
\includegraphics[width=.96\linewidth]{weights.pdf}
\caption{Absolute coefficient weights for three uniform networks. The rotation is at \(0\) and the receiver is on \(26\). The lower and upper weights are restricted to the negative interval, while \(W\) includes both signs and all shells. The logarithmic scale exposes the change of the denominator on O8.}
\label{fig:weights}
\end{figure}

The joint residual norm is below \(0.43\%\) on all three graphs (Table~\ref{tab:weights}). Only O8 meets a \(10\%\) norm tolerance with the lower family alone. With this grouping the two families have disjoint nonzero support, so \(R(\ell)+R(h)=1+R(\ell+h)\). The comparison of the two sums of weights was known from exploratory work. Subtraction on common groups imposes the additional requirement of matching the complex coefficients.

The change in the normalized weight is easier to interpret alongside Fig.~\ref{fig:weights}. From O6 to O8 the lower weight changes by a factor of \(0.777\), while the interval weight changes by \(0.114\) as the upper contribution becomes small. The total \(W\) falls to \(0.00204\) of its earlier value. Closing the cycle increases the absolute upper weight by a factor of \(532\), but \(W\) increases by a factor of \(345\), so the upper fraction increases by a factor of only \(1.54\). Graph extension changes the branching at the source and the preparation as well as the size. These three examples cannot isolate a size law.

\FloatBarrier
\section{Discussion and conclusions}\label{sec:discussion}

Weakening two opposite bonds of the cycle reverses which end responds more strongly in each observation window. A small splitting of a pair of triplet modes suffices to change the sign of the relevant beat. This explains why the effect can be large long after a small change of coupling. The same four modes enter a second measurement through their phase relative to the singlet. An energy error almost common to all four can accumulate for the whole duration of the experiment while having little effect on the leg pattern.

The eighth-order Hamiltonian with a common state and detector map resolves both effects for the supplied preparation in the two configurations studied. This result depends on the observable and the duration. A longer experiment can make a smaller error in a mean frequency important. A leg measurement can instead benefit more from propagating a weak component outside the main band. These distinct sources of error explain why increasing the expansion order does not improve every score together.

\begin{table}[htbp]
\centering
\caption{Evidence and scope of the conclusions.}
\label{tab:scope}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.265\linewidth}>{\raggedright\arraybackslash}p{.298\linewidth}>{\raggedright\arraybackslash}p{.365\linewidth}@{}}
\toprule
Finding & Test & Scope\\
\midrule
Joint accuracy for transport and phase &
Full and effective traces with common inputs &
Two configurations used for order selection, uninterrupted evolution and fixed times.\\
Different sensitivity to level errors &
Quartet beats, mean shift and separate changes of map and generator &
The quartet explains the interchange. The band calculation gives the physical detector rates.\\
Convergence at the working coupling &
Canonical coordinates and integer inequalities &
The two symmetrized stored matrices. The proof gives no ordering of observable errors.\\
Weak interband interference &
Full eigenpairs, continuous window integrals and grouped coefficients &
Selected bins and one negative interval on three finite graphs. Spectral weights depend on the preparation and detector.\\
\bottomrule
\end{tabular}
\end{table}

The fast components give a complementary limit on what one band can do. They occur in the full signal and have frequencies set by the separation between shells. Restricting the dynamics to the main band removes their partners in the interference measurement, even with a converged generator. Their high frequency in transport units reflects a finite microscopic gap viewed over a long microscopic time. Their small weights depend on the state and matrix elements, and vary substantially across the graphs.

All of these conclusions concern conditional responses in a finite model with the matter states, links and graph supplied. The interband analysis uses full eigenpairs and measures coherence between dressed levels. The two quarter turns produce exactly the same distribution of bare occupation at every time even while their received coherences differ. A quantitative test on a new network would require fixing the approximation and the preparation before evaluating that network's full signal.

\FloatBarrier
\section*{Data and code availability}
The Version~1 archive (\texttt{DPPUv8-paper16-v1.zip}) contains the article, \LaTeX{} sources, reduced matrices, detector data, numerical tables and Python programs. The README in \texttt{DPPUv8-paper16/} gives the reproduction commands. Appendix~\ref{app:checks} describes the numerical checks and the scope of the programs.
\section*{Acknowledgments}
The author acknowledges Claude Opus 5.5, Gemini 4 Neon, GPT Astra 6.3 and Grok 4.7 for assistance in December 2026 with numerical analysis and cross-checks, review of the results and outline, and preparation of the English manuscript and figures. The author takes responsibility for the content and remaining errors.

This work was developed within the informal collaborative project \textbf{DPPU} (\textbf{D}onut-like topology, \textbf{P}lanck-scale compactness, \textbf{P}recession dynamics, \textbf{U}niverse).
\appendix
\section{Matrix elements, measurement conventions and numerical checks}\label{app:numerics}

\subsection{Link and vertex conventions}
We label an edge by its endpoint pair, regardless of its orientation.
For the link variables we orient every edge from \(\{0,3,5,6\}\) to \(\{1,2,4,7\}\).
For \(h\in Q_8\), use the electric basis \(\sqrt{\dim\rho}\,\rho(h)_{ij}\) with inner product given by the uniform group average.
The four characters assign independent signs to \(i\sigma_x\) and \(i\sigma_y\), and all assign \(+1\) to \(-I\).
The remaining irrep is \(\mathrm f(h)=h\).

Write \(\lvert\varnothing\rangle\) for the empty rotor. Use the index order \(0,1\) with left spins \(\uparrow,\downarrow\), and \(\epsilon_{01}=-\epsilon_{10}=1\), \(\epsilon_{00}=\epsilon_{11}=0\).
The only nonzero blocks of the projected rotor coordinates are
\[
 \langle a i|G_{bj}|\varnothing\rangle
 =\delta_{ab}\delta_{ij}/\sqrt2,\qquad
 \langle\varnothing|G_{bj}|a i\rangle
 =\epsilon_{ba}\epsilon_{ji}/\sqrt2 .
\]
At fixed link variable on \(p\to q\), the action on the two rotors is
\begin{equation}
 W_{pq}(h)=\sum_{a,i,j}\overline{\mathrm f(h)_{ij}}\,
             G_{a i}^{\dagger}(p)G_{a j}(q).
\end{equation}
We take its electric matrix elements by summing over the eight values of \(h\) with weight \(1/8\).
At a vertex \(p\) take all orthonormal columns spanning the image of
\[
 \frac18\sum_{g\in Q_8}
   \bigotimes_{e\ {\rm out}}\overline{\rho_e(g)}
   \ \otimes\!
   \bigotimes_{e\ {\rm in}}\rho_e(g)
   \ \otimes R_p(g),
 \qquad
 R_p(g)=
 \begin{cases}
  \mathrm f(g)&\text{occupied},\\
  1&\text{empty}.
 \end{cases}
\]
Contracting these tensors retains every invariant multiplicity.
For example, three incident doublets and an occupied rotor give four invariant tensors.
The remaining free indices are left-spin words with equal numbers of up and down spins.

\subsection{The invariant computational space}
The above construction gives \(121\,413\) zero-magnetization basis states before reduction.
For each pattern of doublet links and each electric energy, group the representation and vertex multiplicities into a right space.
Every member has the same occupied sites.
In a nonzero transition between two groups, precisely one link switches between a character and a doublet, since \(\mathrm f\otimes\mathrm f\) contains the four characters once each and \(\mathrm f\) times a character is equivalent to \(\mathrm f\).
The left operation is spin transport or singlet insertion or removal.
Thus one nonzero left-spin matrix element suffices to obtain the corresponding right matrix up to a scalar.

Start with the full right spaces of all shortest coverings and zero columns elsewhere.
Apply the right transition blocks in both directions, projecting the new columns off the span already present at the destination.
Append left singular vectors with residual singular values above \(10^{-10}\) and iterate until no dimension grows.
Restore all left words in each retained block.
We used one BLAS thread during construction because numerical choices of basis in degenerate subspaces can change individual columns.
Writing \(R\) for the resulting isometry, we check closure by comparing \(HR\) with \(R(R^\dagger HR)\).
For opposite-edge weakening the largest absolute entry of the difference was \(2.12\times10^{-16}\).
The resulting \(28\,227\)-dimensional space includes excursions to higher electric energies.
Throughout, full evolution means propagation in this space without a restriction to the excitation band.

\subsection{Preparation and local contractions}
The uniform Hamiltonian \(H_{\rm u}\) at \(t_*\) has a singlet ground state \(g\).
Its energy is \(E_g=-2.031254378721039\).
In the notation of Section~\ref{sec:generator}, let \(a_{2,N},a_{4,N}\) be the expansion coefficients for shortest coverings at occupation \(N\) in the singlet sector.
We diagonalize the truncated matrix in each sector and set
\begin{align}
 \widehat E_N&=-N/4+t_*^2\lambda_{\min}(a_{2,N}+t_*^2a_{4,N}),\\
 \omega_c&=\widehat E_6-\widehat E_8=0.49290479307674295 .
\end{align}
The pair-removing part of \(W_e\) is \(C_e^-=\sum_{N\ge2}P_{N-2}W_eP_N\).
For \(\ell=2\) the unnormalized filtered amplitude is
\begin{equation}\label{eq:preparation}
 \chi=\exp\!\left[-\tfrac12\bigl(128\ell[H_{\rm u}-(E_g+\omega_c)I]\bigr)^2\right]
       \frac18\sum_e C_e^-g .
\end{equation}
We applied the Gaussian with a Chebyshev polynomial of degree \(11\,286\).
Then \(\|\chi\|^2=0.0237275261\) and \(\psi=\chi/\|\chi\|\).
The vacancy component at the sender has probability \(0.41539\) and is unchanged by all four rotations in Eq.~\eqref{eq:source}.

On the accepted states of leg \(26\), in order \(2,6\) even though the link points from \(6\) to \(2\), the contractions are
\[
 s_{26}=(x_{\uparrow\downarrow}-x_{\downarrow\uparrow})/\sqrt2,\qquad
 r_{26,0}=(x_{\uparrow\downarrow}+x_{\downarrow\uparrow})/\sqrt2 .
\]
Here each \(x\) is a vector of amplitudes at fixed local spins.
The detection probability sums the squared norms of \(r_{26,0}\), \(x_{\uparrow\uparrow}\) and \(x_{\downarrow\downarrow}\).
No additional normalization by the probability of the occupation and link conditions enters either readout.
To reproduce Eq.~\eqref{eq:fixedaxis}, take the argument of
\[
 \frac{1}{513}\sum_{j=0}^{512} z_{\rm u}(T_j')e^{-2.538i T_j'},
 \qquad T_j'=36+36j/512 ,
\]
where \(z_{\rm u}\) uses full uniform evolution.

\subsection{Propagation and precision}
At \(t_*\) the output interval is \(\Delta u=4\).
We advance two inputs at a time in double precision on a GPU using a Chebyshev expansion~\cite{talezer}.
Let \(c\) and \(b\) be the midpoint and half-width of the spectral interval from the row bounds of \(H\).
For \(B=(H-cI)/b\), the propagator at lag \(v\), up to a common phase, is
\[
 J_0(bv)I+2\sum_{m\ge1}(-i)^m J_m(bv)\,\mathrm T_m(B),
\]
where \(J_m\) is a Bessel function and \(\mathrm T_m\) a Chebyshev polynomial of the first kind.
We evaluate 32 successive output times from one recurrence and restart at the last state.
With \(x=b\max v\) in a block we use a nominal term count \(\lfloor x+19x^{1/3}+48\rfloor\) and check that the final 16 coefficients are below \(10^{-14}\) in magnitude.

For opposite-edge weakening the largest drifts in squared norm and energy were below \(2.87\times10^{-10}\) and \(4.38\times10^{-10}\), respectively.
A separate CPU calculation used all eigenpairs of the spin-zero and spin-one blocks at \(T=0,921,943.75,1021.21875,1045,1150,1200\).
It shared the basis and local edge matrices and reconstructed the preparation and the change in couplings.
The largest discrepancies were below \(1.61\times10^{-8}\) pp for the legs and \(3.10\times10^{-10}\) for \(z\).

A separate expansion of the spectral projector by the resolvent reproduced the contribution \(t_*^6 a_8\) to the transport generator to within \(1.52\times10^{-18}\) per entry.
Using the 160-dimensional matrix exponential and evaluating the detectors in physical coordinates at \(T=0,941,1045,1150,1200\) gave differences below \(1.82\times10^{-10}\) pp and \(5.50\times10^{-12}\) for the two readouts.
These comparisons test the numerical implementations at the stated times. The convergence argument is given in Appendix~\ref{app:convergence}.

\section{Convergence of the canonical expansion}\label{app:convergence}

Proposition~\ref{prop:convergence} concerns two fixed matrices. We describe the finite arithmetic checks first, then prove the real and complex statements. In the complex disk we need control of both the band projector and its overlap with the seed space. The second step allows us to take the inverse square root in Eq.~\eqref{eq:canonical}.

\subsection{Finite matrices and integer inequalities}
Interpret each stored binary number in the supplied matrices as an exact dyadic rational. Let \(U\) denote the uniform transition matrix, with the signed change in the two edges added for opposite-edge weakening. In this appendix we take
\[
 V=\tfrac12(U+U^{\mathsf T}),\qquad A(s)=D+sV,\qquad s\in\mathbb C .
\]
The \(160\) columns of \(J\) are the unit vectors at precisely the zero entries of the diagonal \(D\). All remaining diagonal entries \(D_i\) have \(|D_i|\ge 1/2\). Set \(r=1/4\). At zero coupling, 70 entries lie below \(-r\) and 230 lie below \(r\).

The undirected graph of nonzero entries of \(V\) has \(171\,802\) edges in each configuration and no loops. Assign opposite signs to neighbors, starting each component that meets a seed at a positive seed. For the other components start at the first vertex in matrix order with positive sign. Checking every edge and every seed gives \(11\,680\) positive and \(16\,547\) negative vertices, with no sign conflict. This signing is used only for the full 160-column band. No constraint on signs across spin matrix elements enters the construction. The diagonal sign matrix \(\Gamma\) satisfies
\begin{equation}\label{eq:parity}
 \Gamma J=J,\qquad \Gamma D\Gamma=D,\qquad
 \Gamma V\Gamma=-V,\qquad J^{\mathsf T}VJ=0 .
\end{equation}

Write \(C_{ij}=|V_{ij}|\). The complex circle and the two real endpoints require different row bounds. For the circle take
\[
 d_i^\circ=\big||D_i|-r\big|,\qquad C^\circ=C .
\]
For \(b=-r,r\) retain only transitions on the same side of \(b\),
\[
 d_i^b=|D_i-b|,\qquad
 C^b_{ij}= C_{ij}\,\mathbf 1_{\{(D_i-b)(D_j-b)>0\}} .
\]
For each configuration and each \(\alpha\in\{\circ,-r,r\}\) the certificate supplies a vector of positive integers \(w^\alpha\), each entry at most \(2^{25}\). Define
\begin{equation}\label{eq:weightedrows}
 L_\alpha=\max_i\frac{\sum_j C^\alpha_{ij} w^\alpha_j}{d_i^\alpha w^\alpha_i}.
\end{equation}
The following numbers are strict upper bounds.
\begin{center}
\begin{tabular}{lrrr}
\toprule
Configuration & \(L_\circ\) & \(L_{-r}\) & \(L_r\)\\
\midrule
Uniform & 14.343339 & 7.107002 & 7.852089\\
Opposite-edge weakening & 14.323352 & 7.089213 & 7.816157\\
\bottomrule
\end{tabular}
\end{center}
To reproduce the check, multiply all entries by \(h=2^{69}\). This scale makes the symmetrized entries integers. Perform the signed additions and the average of the two orientations before taking absolute values. For each displayed bound \(m/10^6\), the accompanying verifier tests
\begin{equation}
 10^6\sum_j (h C^\alpha_{ij}) w^\alpha_j
 < m (h d_i^\alpha) w^\alpha_i
\end{equation}
on all \(28\,227\) rows using integer arithmetic. These inequalities give \(L_\circ<1793/125\) and \(L_{\pm r}<32/3\). Only the inequalities enter the proof, so the method of finding the weights is immaterial.

\subsection{Separation on the real axis}
Fix \(b=\pm r\) and real \(|s|\le 3/32\). Compress \(A(s)-bI\) to the coordinates with \(D_i<b\), and separately to those with \(D_i>b\). In each compression, conjugation by the diagonal weights, in the order \(W^{-1}(A(s)-bI)W\) with \(W=\diag(w^b_i)\) restricted to that block, gives off-diagonal absolute row sum at most
\[
 |s| L_b d_i^b < |D_i-b| .
\]
The Gershgorin disks of the first compression lie in the open left half-plane and those of the second in the open right half-plane. The original compressions are Hermitian, hence respectively negative and positive definite. Their coordinate spaces have complementary dimensions. By the variational principle these dimensions give lower bounds on the negative and positive eigenvalue counts of the full matrix. The bounds exhaust its dimension even with the cross terms restored. Thus no eigenvalue equals \(b\) and the number below \(b\) is unchanged. Subtracting the two counts gives \(230-70=160\) levels in the interval.

\subsection{Analyticity of the projector and the canonical coordinates}
Let \(|s|<125/1793\) and \(q=(1793/125)|s|<1\). At each \(|\zeta|=r\) choose a diagonal square root \(R=(\zeta I-D)^{-1/2}\), using the same root on all seed coordinates. The choice is pointwise and need not be continuous around the circle. Put \(B=sRVR\) and \(d=\diag(d_i^\circ)\). The reverse triangle inequality gives the entrywise bound
\[
 |B|\ \le\ |s|d^{-1/2} C d^{-1/2}.
\]
Applying the right side to the vector of absolute values of any input bounds the Euclidean norm of its image under \(B\). The real symmetric matrix \(d^{-1/2} C d^{-1/2}\) has operator norm equal to its spectral radius. It is similar to \(d^{-1} C\), whose spectral radius is bounded by \(L_\circ\) by diagonal scaling with \(w^\circ\) in Eq.~\eqref{eq:weightedrows}. Hence \(\|B\|_2\le q\). With \(Z=(I-B)^{-1}\), the resolvent is \(RZR\), and
\begin{equation}
 \Pi(s)=\frac{1}{2\pi i}\oint_{|\zeta|=r}(\zeta I-A(s))^{-1}\,\dd\zeta
\end{equation}
is holomorphic in \(s\). Its rank is locally constant and equals 160 throughout the disk.

To control \(G(s)=J^{\mathsf T}\Pi(s)J\), use \(RJ=\zeta^{-1/2}J\) to write
\begin{equation}
 \zeta J^{\mathsf T}(\zeta I-A(s))^{-1}J=J^{\mathsf T}ZJ .
\end{equation}
For the Hermitian part \(\operatorname{Re}Z=(Z+Z^\dagger)/2\), the identity \(BZ=Z-I\) yields
\begin{align}
 2\operatorname{Re}Z
 &= I+Z^\dagger(I-B^\dagger B)Z \nonumber\\
 &\succeq I+(1-q^2)Z^\dagger Z
 \succeq \frac{2}{1+q} I ,
\end{align}
since \(\|Z^{-1}\|_2\le 1+q\). Averaging the compressed resolvent multiplied by \(\zeta=r e^{i\theta}\) over \(0\le\theta\le 2\pi\) gives \(G(s)\). Consequently
\[
 \operatorname{Re}G(s)\succeq (1+q)^{-1}I .
\]
At \(s=t_*\) the lower bound is \(2000/3793\). Throughout the disk the spectrum of \(G(s)\) lies in the open right half-plane. The principal inverse square root is therefore holomorphic, as follows by applying the contour formula for \(z^{-1/2}\) locally around that spectrum.

For real \(s\) the projector is orthogonal and commutes with \(A(s)\). Equation~\eqref{eq:canonical} consequently has the continuation
\begin{equation}\label{eq:holomorphic}
 s^2 K(s)=G(s)^{-1/2}J^{\mathsf T} A(s)\Pi(s)J G(s)^{-1/2}.
\end{equation}
This expression uses no complex conjugation of an \(s\)-dependent matrix. The constant and linear terms vanish because \(J^{\mathsf T}D=0\), \(\Pi(0)J=J\) and \(J^{\mathsf T}VJ=0\). The singularity of \(K\) at zero is removable. Equation~\eqref{eq:parity} gives \(\Pi(-s)=\Gamma\Pi(s)\Gamma\) and then \(K(-s)=K(s)\). Holomorphy in finite dimension gives operator-norm convergence throughout the disk. This proves Proposition~\ref{prop:convergence}.

\subsection{Computing the coefficients and checking the reference}
For real \(t\) near zero let
\[
 Y=\Pi JG^{-1},\quad J^\dagger Y=I,\quad
 S=(Y^\dagger Y)^{1/2}=G^{-1/2},\quad M=J^\dagger A(t)Y .
\]
The range of \(Y\) is invariant, so \(A(t)Y=YM\). Since \(F=YS^{-1}\), the canonical matrix satisfies \((t^2K)S=SM\). Write \(X_n,S_n,M_n\) for the coefficients of \(t^n\) in \(Y,S,M\), respectively. We have \(X_0=J,\ S_0=I,\ M_0=0\) and \(J^\dagger X_n=0\) for \(n\ge 1\). Projecting the invariant-space equation onto the two coordinate spaces gives, for \(n\ge 1\),
\begin{align}
 M_n&=J^\dagger V X_{n-1},\\
 X_n&=-D_Q^{-1}Q\left(VX_{n-1}-\sum_{j=1}^{n-1}X_{n-j}M_j\right).
\end{align}
Matching powers in \(S^2=Y^\dagger Y\) and \((t^2K)S=SM\) then yields
\begin{align}
 2S_n&=\sum_{j=0}^{n}X_j^\dagger X_{n-j}-\sum_{j=1}^{n-1}S_jS_{n-j},\\
 a_n&=M_n+\sum_{j=1}^{n-1}(S_j M_{n-j}-a_{n-j}S_j).
\end{align}
Here \(a_1=0\). Evenness eliminates all odd \(a_n\), although the map \(F\) itself can have odd terms. In particular \(K(t)-H^{(8)}=O(t^8)\) near zero.

For a numerical reference at \(t_*\) we solved the invariant-space equation directly. Starting with \(Y=J\), we updated \(M=t_*J^\dagger VY\) and replaced \(QY\) by \(-D_Q^{-1}Q(t_*VY-YM)\), keeping \(J^\dagger Y=I\). In both configurations the largest entrywise update fell below \(2\times10^{-15}\) in 33 iterations. The smallest eigenvalues of \(G\) were \(0.849980\) and \(0.850175\), respectively. After orthonormalization the largest entry of the residual \(A(t_*)F/t_*^2-FK\) in absolute value was below \(1.96\times10^{-13}\). Using the band projector from independent sparse eigenpairs resolved by total spin gave \(K\) within \(3.50\times10^{-13}\) entrywise.

\subsection{Scope of the bound}
For comparison, the general sufficient radius in Ref.~\cite[Lemma~3.4]{bravyi} for a zero-width interval with gap \(1/2\) is \(1/(32\|V\|_2)\). This quantity is below \(0.04465\) since an entry of \(V\) exceeds \(0.70\) in magnitude. The weighted estimate certifies convergence at \(1/16\) while leaving the actual radius undetermined. Both \(5/64\) and \(3/32\) lie outside the certified disk even though the band remains isolated there on the real axis.

In floating-point calculations the largest entry of \(U-U^{\mathsf T}\) in absolute value was below \(3.34\times10^{-16}\). We computed the numerical coefficients with the stored entries and symmetrized the resulting matrices at each order. The proof applies to the exact symmetrization defined above. Roundoff can split equal shell energies or break commutation with total spin squared at the level of the stored entries. The spin-resolved argument in Appendix~\ref{app:modes} therefore uses the symmetry of Eq.~\eqref{eq:microscopic} directly. It gives no rounding bound relative to the original rotor matrix elements or for the numerical outputs. It also leaves open the complex branches of individual eigenvalues and the rate or monotonicity of error reduction. With the map \(F_2\) and the frozen residual held fixed, convergence of the generator alone does not imply convergence of the measured signals to the full evolution.

\section{Four modes, a midpoint pulse and interband gaps}\label{app:modes}

\subsection{Leg coordinates and the beat identity}
Choose the prepared singlet \(\psi\) real and form the four local vectors
\[
 X_{\rm loc}=(\Sigma_0^z\psi,\Sigma_7^z\psi,\Sigma_6^z\psi,\Sigma_4^z\psi).
\]
The sites are the leaves in the order of Eq.~\eqref{eq:four}. If \(P_4\) is the projector onto the lowest four spin-one eigenstates of \(H^{(8)}\), set
\[
 Y=P_4 F_2^\dagger X_{\rm loc},\qquad B=Y(Y^\dagger Y)^{-1/2}.
\]
The least singular value of \(Y\) exceeds \(0.1\) in both cases. Using the projector avoids choosing individual vectors in the degenerate pair. The first row of \(B^\dagger H^{(8)}B\) gives \((d,a,\kappa,b)\). Reconstructing the other rows by the permutations in Eq.~\eqref{eq:four} reproduces every entry to within \(10^{-13}\). This is a numerical identification in the specified leg basis.

The two neighbor permutations commute and square to the identity. The four simultaneous sign pairs \((s,r)\in\{1,-1\}^2\) give eigenvalues \(d+sa+rb+sr\kappa\). A unit vector on the first leg has equal squared overlap with all four sign pairs. Dropping the common phase \(e^{-idT}\), the amplitudes at the two ends are
\[
 u_{01,26}(T)=\tfrac12\left[e^{-i\kappa T}\cos((a+b)T)
                  \ \mathbin{\pm}\ e^{i\kappa T}\cos((a-b)T)\right] ,
\]
with the upper sign at \(01\). Subtracting the squared moduli gives Eq.~\eqref{eq:beats}. Direct four-state evolution and the identity agree within \(10^{-10}\) on the sampled grid. The identity compares only the two ends. Computing all four ideal window means from the displayed coefficients gives the smallest lead in the first weakened window, with \(0.596\) on \(26\) and \(0.333\) on \(37\). These are unit-normalized weights.

\subsection{Midpoint reversal}
In the four-leg basis \(P_{\rm leg}=\diag(1,-1,1,-1)\) anticommutes with each neighbor permutation and commutes with their product. Thus
\[
 e^{-iH_{\rm leg}T/2}P_{\rm leg}e^{-iH_{\rm leg}T/2}
 =P_{\rm leg}e^{-i(dI+\kappa A_{\rm leg}B_{\rm leg})T}.
\]
Acting on the first leg gives \(p_{26}^{\rm leg}=\sin^2(\kappa T)\). This observation alone cannot fix the sign of \(\kappa\).

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[thick,-{Latex}] (0,0)--(12,0);
\foreach \x/\t in {0/0,5.7/575,11.4/1150}{
 \draw[thick] (\x,-.11)--(\x,.11);
 \node[below] at (\x,-.1) {\(T=\t\)};}
\node[above] at (0,.12) {\(A\) or \(Z\)};
\node[above] at (5.7,.12) {\(I\) or \((I-2D_{37})(I-2D_{45})\)};
\node[above] at (11.4,.12) {Read all legs};
\end{tikzpicture}
\end{center}

The physical pulse multiplies amplitudes by \(-1\) for each detected triplet on \(37\) or \(45\). These projectors commute. We compare each pulsed response with the unpulsed response at the same final time. In the full calculation \(y_{26}\) goes from \(1.012\) to \(54.002\) pp and \(y_{01}\) from \(56.106\) to \(4.195\) pp. In the pulsed \(Z\) trial the probability of at least two simultaneous detections is \(0.09236\%\), and that of no detections is about \(41.66\%\). The leg data do not define a normalized probability of state transfer.

For this separate test a sixth-order calculation preceded the full comparison. It used \(F_2\), propagated the band for one half-interval and carried the remainder as a separate static component. Either the pulse or the identity acted on each component in physical coordinates. Each was projected and split again for the second interval. We added the final probabilities of the resulting components incoherently. The maximum absolute error in the four changes was \(0.2012\) pp, within the \(5\) pp tolerance. The eighth-order pulse protocol has not been tested.

\subsection{A sign control and a sector shift}
For uniform couplings the central degeneracy allows a three-frequency diagnostic. We used
\begin{equation}\label{eq:three-lines}
 z_{\rm line}(T)=A_0 e^{icT}
  \big[2e^{i\kappa T}\cos(2jT)-2e^{-i\kappa T}\big].
\end{equation}
Here \(c=2.5334651091,\ j=0.0150263293,\ |\kappa|=0.0014624927\) come from the full spectrum. The ideal three coefficients are proportional to \((1,-2,1)\) in outer, central, outer order. With positive \(\kappa\) a complex least-squares calibration on 3\,073 samples in \(36\le T\le144\) gave \(A_0=0.000205273-0.160597535i\). Keeping \(A_0,c,j\) fixed, reversing \(\kappa\) conjugates the bracket and preserves the modulus. The phase test in Appendix~\ref{app:controls} depends on this calibration and on the endpoint convention. It does not identify a unique microscopic path.

In Eq.~\eqref{eq:shift} the change of the spin-one energy multiplies spin-one \emph{bra} terms by \(p=\exp[i(c_8-c_6)T]\) and spin-one \emph{ket} terms by \(p^*\). If \(a'\) and \(b'\) denote the two cross terms and \(r\) the unchanged contribution, then
\[
 z_6=a'+b'+r,\qquad z_{\rm shift}=p a'+p^* b'+r .
\]
This explains how the modulus can change even though every triplet spacing stays fixed. Reconstruction by this formula agrees with direct propagation within \(4.55\times10^{-12}\). The maximum change in modulus is \(0.002492\) and \(0.002297\), respectively.

\subsection{Second-order shifts of the neighboring shells}
Here we use the rotor Hamiltonian of Eq.~\eqref{eq:microscopic} with its exact shell energies and spin symmetry. The convention of exact dyadic entries in Appendix~\ref{app:convergence} is specific to the finite-matrix certificate. For the spin-resolved argument define
\[
 \mathcal A=\{0,3,5,6\},\qquad N_{\mathcal A}=\sum_{p\in\mathcal A}n_p,\qquad
 \Gamma_s=(-1)^{N_{\mathcal A}+1}.
\]
Every edge has one endpoint in \(\mathcal A\). Each nonzero hopping, pair creation or pair removal matrix element flips the occupation at that endpoint. Thus \(\Gamma_s V\Gamma_s=-V\). Both \(D\) and total spin squared preserve \(N_{\mathcal A}\), as does the reduction in Appendix~\ref{app:numerics}. This physical signing can differ from the signing in Eq.~\eqref{eq:parity} on components disjoint from the main seeds.

Let \(J_\lambda\) embed the whole eigenspace of \(D\) at \(\lambda=0,-1/2\) isometrically and let \(Q_\lambda=I-J_\lambda J_\lambda^\dagger\). A shortest covering has \(N_{\mathcal A}=N/2\), so \(\Gamma_s J_\lambda=\eta_\lambda J_\lambda\) with \(\eta_0=+1\) and \(\eta_{-1/2}=-1\). On a small circle about either isolated energy, the resolvent has a uniformly convergent Neumann series for sufficiently small \(|t|\). Its spectral projector and the canonical map defined as in Eq.~\eqref{eq:canonical} satisfy, for real \(t\) near zero,
\[
 \Pi_\lambda(-t)=\Gamma_s\Pi_\lambda(t)\Gamma_s,\qquad
 F_\lambda(-t)=\eta_\lambda\Gamma_s F_\lambda(t).
\]
The compressed Hamiltonian is therefore even in each spin sector. Its first excursion is \(t\,Q_\lambda(\lambda-D)^{-1}Q_\lambda VJ_\lambda\), with the inverse on the complement. Returning to the shell gives
\[
 F_\lambda^\dagger(D+tV)F_\lambda
  =\lambda I+t^2 B_\lambda+O(t^4),\qquad
 B_\lambda=J_\lambda^\dagger VQ_\lambda(\lambda-D)^{-1}Q_\lambda VJ_\lambda .
\]
The operator remainder bounds the changes of the ordered eigenvalues in each spin block, including degeneracies. Subtracting the mean of the four lowest spin-one eigenvalues of \(B_{-1/2}\) from the lowest singlet eigenvalue of \(B_0\) gives \(d_-=-4.07357,-3.98621\). Hence \(g_-=\tfrac12+d_-t^2+O(t^4)\). This local argument assigns no common convergence radius to the different shells.

For the upper comparison we evaluate the second-order matrix on all 88 singlets in the shell at \(+1/2\), retaining the excess-flux seeds in the calculation. The mean of ranks 39 and 40 minus the mean of the lowest four spin-one levels of \(B_0\) gives \(d_+=5.75811,5.69888\). The gap to the other upper eigenvalues of the second-order matrix exceeds \(0.2385\). The least squared singular value of the overlap with the tracked upper subspace is at least \(0.96205\) over the six comparisons. On the uniform graph \((g_+-1/2)/t^2\) takes the values \(5.50916,5.61309,5.69194\) as \(64t\) decreases from four to two. This comparison provides numerical support for the assignment at the sampled couplings. It gives no uniform remainder bound for the upper branch.

\section{Order selection and the prospective transfer test}\label{app:order}

How does the error depend on the order of the generator when we hold the preparation and measurement prescription fixed?
For each configuration we use the same second-order isometry \(F_2\), the same four inputs and the same stationary, incoherently added residual as in Section~\ref{sec:generator}.
Only the even truncation order of the generator varies.
Both full signals were available when we selected the lowest order meeting all four accuracy criteria in both configurations.
No coefficients of the generator were fitted to these signals.

\begin{table}[htbp]
\centering
\caption{Errors on the two interleaved grids of Section~\ref{sec:measurements}.
\(R_y\) is the largest leg RMS error and \(W_y\) the largest absolute window mean error over legs and windows, both in percentage points.
\(R_z\) is the complex RMS error and \(W_z\) the largest absolute window mean error over both fixed quadratures and all windows.
The control reuses the uniform sixth-order prediction unchanged against the weakened full signal.}
\label{tab:orders}
\small
\setlength{\tabcolsep}{3.3pt}
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
&\multicolumn{4}{c}{Odd indices (primary)}&\multicolumn{4}{c}{Even indices}\\
\cmidrule(lr){2-5}\cmidrule(l){6-9}
Order & \(R_y\)&\(W_y\)&\(R_z\)&\(W_z\)&\(R_y\)&\(W_y\)&\(R_z\)&\(W_z\)\\
Limit & 3 & 3 & 0.10 & 0.10 & 3 & 3 & 0.10 & 0.10\\
\midrule
\multicolumn{9}{@{}l}{\emph{Uniform}}\\
2 & 4.76471 & 4.02820 & 0.55825 & 0.69357 & 4.76470 & 4.02769 & 0.55823 & 0.69360 \\
4 & 0.61036 & 0.38130 & 0.73846 & 1.21650 & 0.61035 & 0.38129 & 0.73847 & 1.21643 \\
6 & 0.14779 & 0.19353 & 0.16654 & 0.25292 & 0.14780 & 0.19354 & 0.16654 & 0.25290 \\
\textbf{8} & 0.13101 & 0.18581 & 0.02546 & 0.04283 & 0.13101 & 0.18580 & 0.02546 & 0.04283 \\
10 & 0.13054 & 0.18669 & 0.00452 & 0.00695 & 0.13054 & 0.18668 & 0.00452 & 0.00695 \\
\midrule
\multicolumn{9}{@{}l}{\emph{Opposite-edge weakening}}\\
2 & 3.84258 & 7.09072 & 0.50141 & 0.82880 & 3.84230 & 7.08963 & 0.50138 & 0.82872 \\
4 & 0.52249 & 1.07685 & 0.69804 & 0.80440 & 0.52249 & 1.07667 & 0.69803 & 0.80433 \\
6 & 0.18538 & 0.25002 & 0.16044 & 0.26284 & 0.18539 & 0.25000 & 0.16043 & 0.26283 \\
\textbf{8} & 0.15891 & 0.18243 & 0.02396 & 0.03578 & 0.15891 & 0.18243 & 0.02396 & 0.03577 \\
10 & 0.16186 & 0.18578 & 0.00413 & 0.00618 & 0.16186 & 0.18579 & 0.00413 & 0.00618 \\
\addlinespace
Control & 31.69517 & 50.42872 & 0.48064 & 0.45633 & 31.69551 & 50.42258 & 0.48064 & 0.45626\\
\bottomrule
\end{tabular}
\end{table}

The odd grid has \(15\,360\) late samples and \(1\,280\) per window. The even grid has \(15\,359\) and \(1\,281\).
The choice of grid leaves the decisions unchanged.
All five orders give the correct leading leg in each window.
The two phase-sensitive tests distinguish the eighth order from the lower orders (Fig.~\ref{fig:orderratios}).
At tenth order \(R_z\) falls further, but under opposite-edge weakening \(R_y\) increases slightly.
Even the change from second to fourth order increases \(R_z\) in both configurations.
Convergence of the generator does not imply monotonic improvement of every observable at a fixed time horizon.

\newpage
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.07cm,y=1.08cm,font=\footnotesize,
 uni/.style={draw=teal!78!black,thick},
 opp/.style={draw=orange!83!black,thick,densely dashed}]
\foreach \dx/\titletext in {0/{(a) Leg errors divided by 3 pp},7.2/{(b) Complex errors divided by 0.10}}{
 \begin{scope}[shift={(\dx,0)}]
 \node[anchor=west,font=\small\bfseries] at (-.64,1.60) {\titletext};
 \foreach \tick/\ticklabel in {-1.30103/0.05,-1/0.1,-.52288/0.3,0/1,.47712/3,1/10}{
   \draw[black!16] (-.16,\tick) -- (5.16,\tick);
   \node[anchor=east] at (-.18,\tick) {\ticklabel};
 }
 \draw[black!75] (-.16,0)--(5.16,0);
 \draw[black!55] (-.16,1.24)--(-.16,-1.45)--(5.16,-1.45);
 \foreach \x/\n in {0/2,1.25/4,2.5/6,3.75/8,5/10}
   \node[anchor=north] at (\x,-1.45) {\n};
 \end{scope}
}
\draw[uni] plot[mark=*,mark size=1.65pt,mark options={solid}] coordinates {
  (0.00,0.20092) (1.25,-0.69154) (2.50,-1.19037) (3.75,-1.20806) (5.00,-1.20600)
};
\draw[opp] plot[mark=x,mark size=1.65pt,mark options={solid}] coordinates {
  (0.00,0.37357) (1.25,-0.44497) (2.50,-1.07915) (3.75,-1.21603) (5.00,-1.20812)
};
\begin{scope}[shift={(7.2,0)}]
\draw[uni] plot[mark=*,mark size=1.65pt,mark options={solid}] coordinates {
  (0.00,0.84109) (1.25,1.08511) (2.50,0.40298) (3.75,-0.36821) (5.00,-1.15830)
};
\draw[opp] plot[mark=x,mark size=1.65pt,mark options={solid}] coordinates {
  (0.00,0.91845) (1.25,0.90547) (2.50,0.41970) (3.75,-0.44637) (5.00,-1.20886)
};
\end{scope}
\draw[uni] (1.35,-2.10)--(2.15,-2.10) node[right,black] {Uniform};
\draw[opp] (5.42,-2.10)--(6.22,-2.10) node[right,black] {Opposite-edge weakening};
\end{tikzpicture}
\caption{Worst error relative to its tolerance versus truncation order, on the primary grid. Each point takes the larger of the RMS and window errors in its panel. The vertical scale is logarithmic. Both curves must lie at or below 1 in each panel.}
\label{fig:orderratios}
\end{figure}

\paragraph{What was predicted in advance?}
For opposite-edge weakening we fixed the sixth-order waveforms and scoring procedure before computing the corresponding full evolution.
The control in Table~\ref{tab:orders} tests the effect of leaving the uniform prediction unchanged.
The prospective comparison required improvement over this control for both the pooled leg RMS (equal weights over all legs and late times) and \(R_z\), together with the four absolute tolerances.
The pooled leg RMS fell from \(23.92888\) to \(0.13216\) pp, and \(R_z\) from \(0.48064\) to \(0.16044\).
Both leg tolerances were met. Both complex tolerances were missed.
The prospective test therefore supports transfer of the leg response alone.
The eighth-order result addresses the separate question of joint accuracy on the two configurations used to choose the order.

\section{Reduced descriptions and additional controls}\label{app:controls}

\subsection{Uniform reconstruction and the sign of the opposite-leg coupling}
The uniform leg response was already available for reconstruction when we computed the sixth-order approximation. The long complex trace used the two additional quarter-turn inputs.
In the central window the mean of \(|z|\) is 0.62366 in full evolution and 0.62305 at sixth order.
Yet the perpendicular means are 0.17723 and 0.43014.
This discrepancy motivates a control in which the modulus agrees exactly while the relative phase changes.

In the three-line model of Appendix~\ref{app:modes}, we replace \(\kappa\) by \(k\in\{+\kappa,0,-\kappa\}\) in Eq.~\eqref{eq:three-lines}, keeping \(A_0,c,j\) fixed at the values obtained for the positive sign. Reversing \(k\) conjugates the bracket in that equation and leaves the modulus invariant. The ideal leg weights of Section~\ref{sec:mechanism} also agree for the two signs.

\begin{table}[htbp]
\centering
\caption{Three-line control for the uniform signal. The RMS uses all late primary samples. The other columns give means over \(1025\le T\le1065\) after the common phase rotation for the two quadratures.}
\label{tab:sign}
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
\(k\)&Complex RMS&Parallel&Perpendicular&Mean modulus\\
\midrule
\(+\kappa\)&0.056631& \(+0.59534\)& \(+0.17969\)&0.62273\\
\(0\)&0.517376& \(-0.00552\)& \(+0.01814\)&0.01901\\
\(-\kappa\)&0.719880& \(-0.59588\)& \(-0.17813\)&0.62273\\
\bottomrule
\end{tabular}
\end{table}

The quadratures distinguish the signs under this source, receiver and amplitude convention (Table~\ref{tab:sign}).
The comparison uses full frequencies and an early amplitude fit. It cannot determine the sign of an individual microscopic edge or single out a virtual path.
A separate reconstruction of \(y_{26}\) with calibrated ideal leg weights gave late RMS errors of 1.13524 pp with the opposite-leg term and 35.98830 pp without it.
The calibration intervals differed (\(0\) to \(720\) and \(0\) to \(150\), respectively), so this pair also lies outside the order comparison.

\subsection{Four triplets and a reference singlet}
We next ask how much of the measured signal survives projection onto five states.
We use the sixth-order band Hamiltonian, select the four triplets with largest total squared overlap with the four local vectors in \(X_{\rm loc}\) of Appendix~\ref{app:modes}, and add the singlet with largest overlap with \(X_A\).
We project the sources and the physical detectors onto these five states, without renormalization or a stationary residual.
This procedure retains detector matrix elements omitted by the ideal leg weights derived at eighth order in Section~\ref{sec:mechanism}.

\begin{table}[htbp]
\centering
\caption{Five-state projection at sixth order on the primary grid. Errors use the definitions of Table~\ref{tab:orders}. The sequence lists the leg of largest mean response in each window.}
\label{tab:reduced}
\small
\begin{tabular}{@{}llrrrr@{}}
\toprule
Configuration & Leading legs & \(R_y\) (pp)& \(W_y\) (pp)& \(R_z\)& \(W_z\)\\
\midrule
Uniform & \(01\to26\to01\) &1.70936&2.74058&0.17067&0.25488\\
Opposite-edge weakening & \(26\to01\to26\) &1.63955&2.50093&0.16284&0.26085\\
\bottomrule
\end{tabular}
\end{table}

The five-state projection gives both leading-leg sequences and satisfies both leg tolerances (Table~\ref{tab:reduced}).
It misses both complex tolerances.
With the full sixth-order band and the same omission of the residual, \(R_y\) falls to 0.12791 pp and 0.13116 pp, respectively.
The stationary residual in Table~\ref{tab:orders} changes those values to 0.14779 pp and 0.18538 pp.

\subsection{Which of two nearby peaks is higher?}
We now weaken the two edges \(15,25\) that meet at site \(5\) (Fig.~\ref{fig:adjacent}).
Both weights change to \(39/40\) immediately after the source rotation.
This geometry and the statistic differ from the opposite-edge test.
For each trace we subtract the sampled maximum of \(y_{26}\) over \([920,970]\) from that over \([995,1045]\), using 1\,601 samples per window at spacing \(1/32\).
Positive differences favor the later peak.

\begin{figure}[htbp]
\centering
\begin{minipage}[c]{.40\linewidth}
\centering
\begin{tikzpicture}[x=.86cm,y=.77cm,
 site/.style={circle,draw=black!75,fill=white,minimum size=4.5mm,inner sep=.6pt,font=\small}]
\foreach \i/\x/\y in {0/0/0,1/1.5/0,3/2.9/1.1,2/4.3/0,5/2.9/-1.1,6/5.8/0,7/2.9/2.04,4/2.9/-2.04}
 \coordinate (n\i) at (\x,\y);
\draw[black!65,line width=.72pt] (n0)--(n1)--(n3)--(n2) (n3)--(n7) (n5)--(n4);
\draw[teal!80!black,line width=1.9pt] (n1)--(n5)--(n2);
\draw[orange!88!black,double=white,double distance=.75pt,line width=.7pt] (n2)--(n6);
\foreach \i in {1,...,7} \node[site] at (n\i) {\i};
\node[site,fill=black!85,text=white] at (n0) {0};
\node[teal!80!black,font=\footnotesize] at (1.59,-1.01) {\(15\)};
\node[teal!80!black,font=\footnotesize] at (4.21,-1.01) {\(25\)};
\end{tikzpicture}
\caption{Adjacent-edge weakening. Heavy links meet at \(5\). The double line marks the receiver.}
\label{fig:adjacent}
\end{minipage}\hfill
\begin{minipage}[c]{.57\linewidth}
\centering
\captionof{table}{Later minus earlier peak height (pp). Each column uses its own eigenpairs. The full microscopic difference is \(+2.09298\) pp.}
\label{tab:adjacent}
\small
\setlength{\tabcolsep}{3.3pt}
\begin{tabular}{@{}lrr@{}}
\toprule
Model & Sixth order & Full levels\\
\midrule
Ideal legs & \(-0.53561\)& \(-0.56127\)\\
Four plus one & \(-0.54068\)& \(-0.56642\)\\
Four plus all singlets & \(-0.53872\)& \(-0.56475\)\\
Entire band & \(+2.25553\)& \(+2.22408\)\\
\bottomrule
\end{tabular}
\end{minipage}
\end{figure}

For the adjacent-edge test we reconstruct the leg basis from the four selected modes of this configuration by polar decomposition. We evolve the resulting four-dimensional matrix without imposing the permutation symmetry of Eq.~\eqref{eq:four}. For the ideal legs we scale the weights by 100 times the quartet weight in \(X_Z\).
For the other rows we project each source and detector.
Even with full eigenpairs, the quartet and all 40 main-band singlets put the larger peak first.
Adding the other 68 triplets reverses this ordering (Table~\ref{tab:adjacent}).
Every sign is unchanged if we retain only even or only odd samples of the \(1/32\) grid.

For a decomposition at common times, we now fix the two maxima of the full trace, at \(944.21875\) and \(1021.21875\).
The quartet contributes \(-0.58769\) pp to the difference and the singlets \(+0.00023\) pp.
The 68 other triplets contribute \(+2.78130\) pp including interference within that group.
Their cross term with the quartet contributes \(+0.02431\) pp and all terms involving states outside the band together contribute \(-0.12516\) pp.
The scalar triplet detector has no cross term between total spins zero and one.
The higher second peak thus depends chiefly on the response within the additional triplets.
Correctly predicting which leg leads in broad windows does not ensure that a quartet resolves the relative heights of nearby peaks.
\FloatBarrier

\section{Numerical checks and reproducibility}\label{app:checks}

\subsection{Preparation and time samples}
Section~\ref{sec:measurements} and Appendix~\ref{app:numerics} give the microscopic conventions. In particular, the amplitude filter is applied before normalization. Its center is calculated for the uniform graph. A run with weakened edges reuses all four prepared input columns from that graph. The phase offset is the argument of the mean after demodulation of the full uniform complex signal at angular frequency \(2.538\) over \(513\) samples spaced by \(36/512\). Some of those samples lie halfway between points of the \(1/64\) grid. We use the independently evaluated offset \(1.2535605874100928\) in the scoring code. Inferring it again from the coarser grid would change the reference.

The full traces contain 76\,801 samples including both endpoints. The late interval is open at both ends. The odd and even grids have 15\,360 and 15\,359 late samples, respectively, and 1\,280 and 1\,281 in each closed window. For the pooled error we average the four \emph{squared} leg RMS errors and take the square root. For the phase contribution we sum the second term of the decomposition in Eq.~\eqref{eq:phasemse} over the late samples and divide by the sum of squared complex errors. This weighting suppresses sensitivity to the argument at low amplitude without excluding any times.

\paragraph{Simultaneous detections in the pulse test.}
For the commuting projectors \(D_e\), the coefficient of \(x^m\) in
\[
 \prod_e (I-D_e+xD_e)
\]
projects onto exactly \(m\) detections. Table~\ref{tab:counts} uses the squared norm after this projection. The expectation of \(m\) agrees with the sum of the four single-leg probabilities to within \(10^{-10}\) before rounding.

\begin{table}[htbp]
\centering
\caption{Full probabilities of simultaneous detections at \(T=1150\) on the uniform graph. The pulse, when present, acts at \(T=575\).}
\label{tab:counts}
\small
\begin{tabular}{@{}llrrrrr@{}}
\toprule
Operation & Trial & 0 & 1 & 2 & 3 & 4\\
\midrule
Identity & \(A\) & .99986622 & .00004379 & .00008998 & \(2.18\times10^{-12}\) & \(9.57\times10^{-14}\)\\
Identity & \(Z\) & .41656231 & .58312513 & .00030388 & \(8.68\times10^{-6}\) & \(5.16\times10^{-10}\)\\
Pulse & \(A\) & .99977850 & .00012602 & .00009548 & \(3.96\times10^{-10}\) & \(1.35\times10^{-10}\)\\
Pulse & \(Z\) & .41664589 & .58243054 & .00090818 & \(1.54\times10^{-5}\) & \(2.63\times10^{-9}\)\\
\bottomrule
\end{tabular}
\end{table}

\newpage
\subsection{Map and generator choices}
\paragraph{Reference mean at fixed eighth-order splittings.}
For Eq.~\eqref{eq:shift8} we diagonalize \(K\) and \(H^{(8)}\) in the same spin sectors and subtract their means in the order \(c_{\rm ref}-c_8\). The shifts are \(+6.80529\times10^{-5}\) and \(+6.38451\times10^{-5}\). With the same \(F_2\), input, static residual and reference axis, the two directions of the spin cross term acquire opposite phases as in Appendix~\ref{app:modes}. On the primary grid the complex mean squared errors decrease by \(92.93\%\) and \(96.86\%\). These percentages measure the change under a specified intervention. The phase shares in Eq.~\eqref{eq:phasemse} decompose the unmodified error and include other phase effects.

\begin{center}
\small
\begin{tabular}{@{}llrrrr@{}}
\toprule
& & \multicolumn{2}{c}{Complex RMS} & \multicolumn{2}{c}{Axis window error}\\
\cmidrule(lr){3-4}\cmidrule(l){5-6}
Configuration & Grid & Original & Shifted & Original & Shifted\\
\midrule
Uniform & Odd  & .025458 & .006769 & .042834 & .000258\\
        & Even & .025458 & .006770 & .042832 & .000260\\
Weakened & Odd & .023964 & .004247 & .035779 & .000504\\
        & Even & .023963 & .004247 & .035773 & .000507\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Map and generator comparisons.}
Using the coefficients \(X_n\) from Appendix~\ref{app:convergence}, form \(F_m\) by taking the isometric polar factor of \(\sum_{j=0}^m t^j X_j\). For the map comparisons we use \(m=2,4,6,8\) and the reference \(F\). We pair each with \(H^{(6)},H^{(8)},H^{(10)},K\) and either omit or statically add the residual. The residual is recomputed for each map. Storing the two grids separately gives 160 combinations including the two graphs and both residual prescriptions. The four tolerances hold for the last three generators with each map and either residual prescription. The first generator misses both complex tolerances throughout.

A distinct Rayleigh--Ritz calculation uses \(F_m\) on both sides of the microscopic Hamiltonian to obtain
\[
 K_{{\rm Ritz},m}=F_m^\dagger(D+tV)F_m/t^2 .
\]
For \(m=4,5\) the complex RMS errors are \(0.02650,0.00503\) on the uniform graph and \(0.02624,0.00485\) on the weakened graph. Both constructions change the embedding as well as the generator. The order comparison in Table~\ref{tab:orders} varies only the generator.

For the coupling scan each homogeneous contribution of microscopic order \(j\) to the transport generator at \(t_*\) is multiplied by \((t/t_*)^{j-2}\). The reference invariant subspace is solved afresh for each coupling. The minimum singular value between successive selected subspaces exceeds \(0.9963\). The gap to the next state of the same spin in transport units exceeds \(1.0916\). The scan checks levels at five couplings per configuration. Only \(t_*\) enters Table~\ref{tab:orders}.

\subsection{Frequency selection, grouping and independent checks}
The three comparisons in Sections~\ref{sec:limits} and~\ref{sec:branches} have different denominators. For the reference extension the narrow-interval limit of \(10\%\) applies to residual \emph{power} compared with that before extension. For a selected continuous Hann bin it applies to a complex amplitude difference divided by the full amplitude at that bin. For a full frequency interval it applies to a coefficient norm relative to the norm of the complete signal within the interval, equivalent to \(R\le0.01\). For a selected bin we require both amplitude magnitudes to exceed \(10^{-8}\). For the interval comparison we require \(W_->10^{-14}\). The frequency regions and candidate upper pairs came from exploratory calculations. The bin for each configuration and coupling was fixed from the selected lines before evaluating the corresponding full transform.

For an isolated term the continuous kernel in Section~\ref{sec:branches} follows by expanding \(2\sin^2(\pi T/L)=1-\cos(2\pi T/L)\) and integrating three exponentials. At \(x=0\) its value is \(1\) and at \(x=\pm1\) it is \(-1/2\). The full integrals include both directions of all spin pairs. A separate calculation checked the selected upper levels in another basis, using a Lanczos subspace followed by diagonalization. The maximum difference in the scaled frequencies was below \(1.01\times10^{-11}\). Direct quadrature on the selected terms reproduced the candidate bins and the maximizing bin in all six cases. For the independent check of the full integral, the nearby coefficients and a bound on the omitted integral were shared with the primary computation.

For the three-graph comparison we repeated the grouping with widths \(10^{-10}\) and \(10^{-9}\) in microscopic units. On C8 the coefficient cutoffs \(10^{-17},10^{-16},10^{-15}\) retained \(1\,690\,093,\ 989\,202,\ 561\,041\) terms. The corresponding sums of absolute omitted coefficients were below \(4.754\times10^{-12},\ 2.986\times10^{-11},\ 1.828\times10^{-10}\). Rebuilding the groups at each cutoff gave \(R(\ell+h)=3.81479\times10^{-6}\) to the precision shown in all six cases. Restoring the omitted frequencies with zero coefficients changed a few group boundaries. Including the absolute bound for the missing amplitudes still gave \(R(\ell+h)<3.81487\times10^{-6}\).

For O6 and O8 a separate construction repeated the matrix assembly, preparation, diagonalization and grouping. The four sampled signal values agreed to within \(7.91\times10^{-14}\). For C8 the main calculation regenerated the eigenpairs, while the check used saved coefficients from a separate run of the same full diagonalization method and an independent calculation of the selected upper subspace. This last comparison tests selection and summation and shares the method for the complete spectrum.

\subsection{Files accompanying this version}
The Version~1 archive includes the following checks. Commands and software versions are in the accompanying README.
\begin{itemize}
\item \texttt{check\_axis.py} evaluates the fixed phase offset from the 513 original calibration samples in \texttt{phase\_reference.csv}.
\item \texttt{check\_accuracy.py} calculates Table~\ref{tab:accuracy}, both leading-leg sequences, the fixed-coupling control and the phase shares from the two full and two eighth-order traces. The traces contain detector values at their original numerical precision.
\item \texttt{check\_mean.py} reconstructs the two directions of the coherence and the static term for Eq.~\eqref{eq:shift8}. \texttt{recompute.py} rebuilds the preparation and effective dynamics from the supplied finite matrices and operators.
\item \texttt{certificate.py} checks the weighted row inequalities of Appendix~\ref{app:convergence} using integer arithmetic on the supplied finite matrices. The analytic steps using these bounds are given in that appendix.
\item \texttt{band\_figures.py} and \texttt{signal\_figures.py} draw the numerical figures from the supplied data. The network, pulse sequence and diagrams in Appendices~\ref{app:order} and~\ref{app:controls} are drawn directly in the \LaTeX{} sources.
\item The CSV tables include both grids, the order and coupling scans, the map and residual tests, extension ratios, selected-bin comparisons and the sensitivity of grouped weights. Their column conventions are described in the table directory.
\end{itemize}
The matrix calculation starts in the reduced basis of Appendix~\ref{app:numerics}. As a check on Eq.~\eqref{eq:preparation}, the replay evaluates the Gaussian on the invariant band. Outside it, \(|E-E_*|\ge 1/4\) and the filter is smaller than \(e^{-1400}\) at the stated center. The archive supplies the full detector traces and selected spectral data. The programs do not repeat the complete long-time microscopic propagation or every spin-resolved diagonalization.

\FloatBarrier

\end{document}